\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  english,
  a4paper,
]{article}
\usepackage{xcolor}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{color}
\usepackage{fancyvrb}

\DefineVerbatimEnvironment{Highlighting}{Verbatim}{commandchars=\\\{\}}
\newenvironment{Shaded}{}{}

\newcommand{\NormalTok}[1]{#1}

\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\usepackage{graphicx}
\makeatletter
\newsavebox\pandoc@box
\newcommand*\pandocbounded[1]{
  \sbox\pandoc@box{#1}%
  \Gscale@div\@tempa{\textheight}{\dimexpr\ht\pandoc@box+\dp\pandoc@box\relax}%
  \Gscale@div\@tempb{\linewidth}{\wd\pandoc@box}%
  \ifdim\@tempb\p@<\@tempa\p@\let\@tempa\@tempb\fi
  \ifdim\@tempa\p@<\p@\scalebox{\@tempa}{\usebox\pandoc@box}%
  \else\usebox{\pandoc@box}%
  \fi%
}
\def\fps@figure{htbp}
\makeatother
\ifLuaTeX
\usepackage[bidi=basic,shorthands=off]{babel}
\else
\usepackage[bidi=default,shorthands=off]{babel}
\fi
\ifLuaTeX
  \usepackage{selnolig} 
\fi
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{placeins}
\usepackage{xcolor}
\definecolor{preprintnavy}{HTML}{1B2D41}
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\makeatletter
\@ifundefined{xmpquote}{\newcommand{\xmpquote}[1]{#1}}{}
\makeatother
\hypersetup{
  pdftitle={Prime-Star Localization and Second-Order Spectra of Finite Divisibility Cover Graphs},
  pdfauthor={Idris Ali Shaik},
  pdflang={en},
  pdfsubject={Spectra of finite divisibility cover graphs},
  pdfkeywords={\xmpquote{arithmetic graph}, \xmpquote{divisibility cover
graph}, \xmpquote{adjacency spectrum}, \xmpquote{prime-counting
function}, \xmpquote{eigenvector
localization}, \xmpquote{Feshbach--Schur map}},
  colorlinks=true,
  linkcolor={preprintnavy},
  filecolor={Maroon},
  citecolor={preprintnavy},
  urlcolor={preprintnavy},
  pdfcreator={LaTeX via pandoc}}

\title{Prime-Star Localization and Second-Order Spectra of Finite
Divisibility Cover Graphs}
\author{Idris Ali Shaik}
\date{Version: v1.2 -- referee draft -- preprint · 7 September 2026}

\begin{document}
\maketitle

\begin{center}
\small
Independent researcher, Dubai, United Arab Emirates\\
Email: \href{mailto:shaikidris@apache.org}{shaikidris@apache.org}\quad
ORCID: \href{https://orcid.org/0009-0009-9699-9712}{0009-0009-9699-9712}\\[0.6em]
\textbf{Preprint DOI (all versions):} \href{https://doi.org/10.5281/zenodo.22145761}{10.5281/zenodo.22145761}\\[0.6em]
\textbf{2020 Mathematics Subject Classification:} Primary 05C50; Secondary 11N05\\
\textbf{Keywords:} arithmetic graph; divisibility cover graph; adjacency spectrum;
prime-counting function; eigenvector localization; Feshbach--Schur map\\
\textbf{Paper license:} \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}
\end{center}

\section*{Abstract}\label{abstract}
\addcontentsline{toc}{section}{Abstract}

Let \(G_X\) be the graph on the positive integers \(n\le X\) in which
\(n\) is joined to \(np\) whenever \(p\) is prime and \(np\le X\). Let
\(A_X\) be its adjacency matrix, let \(\lambda_1(A_X)\) be its spectral
radius, and let \(\pi(X)\) count the primes up to \(X\). Then

\[
\lambda_1(A_X)^2
=\pi(X)+4\sum_{p\le X}\frac1{p-1}+o(1).
\]

More generally, fix a finite set \(S\) of primes and retain only the
positive integers divisible by none of the primes in \(S\). Let
\(a_1<a_2<\cdots\) list these integers, and let \(\pi_S\) count the
primes outside \(S\). For every fixed \(j\), the \(j\)-th largest
positive eigenvalue satisfies

\[
\lambda_j(A_{S,X})^2
=\pi_S(X/a_j)
+4\sum_{\substack{p\le X\\p\notin S}}\frac1{p-1}
+c(a_j)+o_{S,j}(1),
\]

where \(c(a)=\sum_{q\mid a,\ q\text{ prime}}(q-5)/(q-1)\). The proof
splits the edges according to whether their prime label exceeds
\(\sqrt X\). The large-prime edges form disjoint stars, while the
remaining adjacency has norm of order \(X^{1/4}/\sqrt{\log X}\) but zero
first-order matrix element on each star eigenvector. An explicit
first-exit resolvent calculation gives a degree-ratio correction with
remainder \(O_{S,j}(1/\log X)\) and localization of the extreme
eigenvectors. The prime number theorem and Mertens estimates then
evaluate that correction as \(4\log\log X\) plus an explicit constant,
yielding the displayed \(o(1)\) formula. The same constant-layer formula
and localization hold uniformly for retained centres
\(a\le(\log X)^{1/2-\varepsilon}\), with finite-sum error
\(O_{S,\varepsilon}(a^2/\log X)\). The paired positive and negative
modes also yield uniform centre--shell adjacency evolution. The explicit
finite correction determines its phase with uniform \(o(1)\) error
whenever \(|t|=o(\sqrt{X\log X}/a^{5/2})\). The uniform finite-prime-sum
law, its largest-eigenvalue specialization, and the explicit-frequency
centre--shell dynamics theorem are formalized in Lean 4 and registered
in the Palomar Registry as PALOMAR-2026-08-29-000017, version 2.

\section{1. Introduction}\label{introduction}

For \(X\ge1\), let \(G_X\) have vertex set
\(\{1,\ldots,\lfloor X\rfloor\}\), with an edge between \(n\) and \(np\)
whenever \(p\) is prime and \(np\le X\). Thus an edge multiplies or
divides by one prime, so \(G_X\) is the Hasse diagram of the
divisibility poset on this finite set. Let \(A_X\) denote its adjacency
matrix. Every vertex is joined to \(1\) by successively removing prime
factors, so \(G_X\) is connected.

Split the edges according to whether their prime label is greater than
\(\sqrt X\). For each centre \(a<\sqrt X\), the large-prime neighbours
are \(ap\) with \(\sqrt X<p\le X/a\); no integer at most \(X\) contains
two distinct prime divisors larger than \(\sqrt X\), so these components
are disjoint stars of degree \(\pi(X/a)-\pi(\sqrt X)\). Each such star
has two nonzero eigenvalues, \(\pm\sqrt{\pi(X/a)-\pi(\sqrt X)}\).

The remaining edges have prime labels at most \(\sqrt X\). Their
adjacency matrix has norm of order \(X^{1/4}/\sqrt{\log X}\), but its
matrix element on the positive eigenvector of any fixed large-prime star
is exactly zero: no small-prime edge has both endpoints in that star.
The corresponding eigenvalue therefore has no first-order displacement,
and its leading correction is quadratic in the small-prime interaction.
A second geometric simplification appears after all complete first-exit
stars are collected: their internal compression contains only the exact
large-prime star forest, so every further small-prime interaction must
leave that block. This source-sensitive two-stage reduction, rather than
a global resolvent bound, is what retains constant-order precision.
Figure~\ref{fig:cover-split} records the split on \(G_{16}\).

The undeleted headline has the elementary finite-prime form

\[
\boxed{
\lambda_1(A_X)^2
=\pi(X)+4\sum_{p\le X}\frac1{p-1}+o(1).
}
\]

For the full statement, fix a finite set \(S\) of primes. Remove every
integer divisible by a prime in \(S\), and write \(G_{S,X}\) and
\(A_{S,X}\) for the resulting graph and adjacency matrix. Let \[
\pi_S(x)=\#\{p\le x:p\notin S\},
\] and let \(a_1<a_2<\cdots\) enumerate the positive integers not
divisible by primes in \(S\). We order the positive eigenvalues of
\(A_{S,X}\) as \(\lambda_1\ge\lambda_2\ge\cdots\), counting
multiplicity. Throughout the fixed-mode results, \(S\) and \(j\) are
fixed before \(X\to\infty\).

Let \(B_1\) be the prime Meissel--Mertens constant, characterized by \[
\sum_{p\le x}\frac1p=\log\log x+B_1+o(1),
\] and define \[
\kappa_S
=B_1-\sum_{p\in S}\frac1p
+\sum_{p\notin S}\frac1{p(p-1)},
\qquad
c(a)=\sum_{\substack{q\mid a\\q\text{ prime}}}\frac{q-5}{q-1}.
\]

Since \((p-1)^{-1}=p^{-1}+[p(p-1)]^{-1}\), Mertens' theorem gives

\[
4\sum_{\substack{p\le X\\p\notin S}}\frac1{p-1}
=4\log\log X+4\kappa_S+o_S(1).
\]

Thus the finite-prime headline above is the \(S=\varnothing\), \(j=1\)
case of the following fixed-mode theorem: for every fixed \(j\),

\[
\boxed{
\lambda_j(A_{S,X})^2
=\pi_S(X/a_j)+4\log\log X+4\kappa_S+c(a_j)+o_{S,j}(1).
}
\]

A prime factor \(q\) of the centre lowers the constant when \(q<5\),
raises it when \(q>5\), and leaves it unchanged when \(q=5\).
Multiplicities do not matter: \(c(a)\) depends only on the distinct
prime divisors of \(a\).

The proof gives three further pieces of information. First, if
\(H_{S,X}\) denotes the adjacency formed by labels at most \(\sqrt X\),
then \[
\|H_{S,X}\|\asymp_S\frac{X^{1/4}}{\sqrt{\log X}}.
\] Second, the eigenvector associated with a fixed \(a_j\) localizes on
its large-prime star at rate \(O_{S,j}(X^{-1/4})\). Third, before using
the prime number theorem and Mertens estimates, the squared eigenvalue
correction is an explicit finite sum over the neighbouring stars reached
by multiplying or dividing \(a_j\) by a small prime, with error
\(O_{S,j}(1/\log X)\). Section 8 derives this finite identity, and its
evaluation gives the displayed constant-order formula. The paired
positive and negative modes also give an adjacency-evolution corollary:
a state begun at a fixed centre oscillates, uniformly in time, between
that centre and the normalized shell of its large-prime leaves. The
explicit finite remainder determines the phase of this oscillation for
times \(o(\sqrt{X\log X})\).

The same formula remains uniform when the centre varies with \(X\): for
every fixed \(\varepsilon>0\), it holds for all retained \[
a\le(\log X)^{1/2-\varepsilon}.
\] At the preceding finite-sum stage the uniform spectral error is
\(O_{S,\varepsilon}(a^2/\log X)\). Consequently the entire growing block
of positive eigenvalues indexed by centres in this window is eventually
simple and ordered by those centres. The fixed-mode localization and
centre--shell evolution also extend uniformly to this block, with error
\(O_{S,\varepsilon}(a^{3/2}X^{-1/4})\) at centre \(a\). Replacing the
exact frequency by the explicit first-exit frequency retains uniform
\(o(1)\) accuracy for \(|t|=o(\sqrt{X\log X}/a^{5/2})\). Three results
from this package are mechanically checked in a companion Lean 4
development: the uniform finite-prime-sum form of Theorem 9.6, its
undeleted root-centred largest-eigenvalue specialization, and the
uniform explicit-frequency centre--shell dynamics bound underlying
Corollary 9.9. They are registered in the Palomar Registry as
PALOMAR-2026-08-29-000017, version 2 {[}22{]}. The exact declaration
names, immutable source commit, pinned dependencies, and reproduction
commands are recorded after Section 10.

Two natural comparison frequencies occur in the proof. The exact star
frequency is \(\sqrt{d_{S,X}(a)}=\sqrt{\pi_S(X/a)-\pi_S(\sqrt X)}\); its
leading displacement restores the missing boundary count
\(\pi_S(\sqrt X)\) after squaring. The finer first-exit calculation
instead compares the squared eigenvalue with \(\pi_S(X/a)\) and exposes
the logarithmic and constant layers.

Other arithmetic graph constructions retain broader divisibility
relations or restrict the vertices to the divisors of one integer
{[}4,5{]}. Cover-matrix spectra have been computed for structured
product posets by Anđelić and da Fonseca {[}6{]}. Graph-index changes
under local perturbations have been studied by Rowlinson {[}7{]} and by
Dalfó, Fiol, and Garriga {[}8{]}. Sparse random graphs also exhibit
extreme eigenvalues governed by high-degree vertices and eigenvectors
localized near them {[}1,2{]}. Frieze and Tsourakakis obtain such a law
from a star-forest decomposition in a random Apollonian model {[}3{]}.
The supremum norm and inverse participation ratio used below make this
deterministic localization quantitative; compare the localized edge
eigenvectors in {[}1,15{]}. Continuous-time adjacency evolution on exact
stars, and transfer from a vertex to a superposition over a vertex
subset, are classical {[}16,17{]}; the adjacency-evolution corollary
below shows that the coherent centre--shell motion persists in the full
arithmetic graph. If \(\Delta\) denotes the maximum degree, the
classical induced-star argument gives \(\lambda_1\ge\sqrt{\Delta}\),
while Hong's bound gives \(\lambda_1\le\sqrt{2m-n+1}\) for a connected
graph with \(n\) vertices and \(m\) edges {[}13{]}. For the present
graph family the first bound is asymptotically sharp, whereas the second
is larger than the true scale by a factor of order
\(\sqrt{\log X\log\log X}\).

The closest arithmetic-matrix lineage begins with the Redheffer matrix.
Barrett, Forcade, and Pollington proved that its spectral radius is
asymptotic to \(\sqrt X\) {[}18{]}, and Barrett and Jarvis obtained
precise expansions for its two dominant eigenvalues {[}19{]}. Kline then
introduced an \(O(X)\)-nonzero descendant with the same determinantal
representation {[}20{]}. Writing \(P(i)\) for the largest prime divisor
of \(i>1\), Kline's matrix \(\mathcal R_X\) has

\[
 (\mathcal R_X)_{ij}=1
 \quad\Longleftrightarrow\quad
 i=j,\quad i=1,\quad\text{or}\quad
 \bigl(i\text{ is squarefree and }i/j=P(i)\bigr).
\]

Thus \(\mathcal R_X\) is nonsymmetric, has unit diagonal and a
distinguished first row, and otherwise keeps only the largest-prime
arrow from each squarefree row. It has \((2+6/\pi^2)X+o(X)\) nonzero
entries. By contrast, \(A_X\) is the symmetric, zero-diagonal cover
adjacency, keeps every prime-labelled cover edge, and has order
\(X\log\log X\) nonzero entries. Kline proved {[}21{]} that the two
dominant eigenvalues of \(\mathcal R_X\) satisfy

\[
r_\pm=\pm\sqrt{\pi(X)}+\frac12\log\log X+O(1).
\]

The spectrum of \(A_X\) is exactly symmetric about zero, and the present
result gives

\[
\lambda_1(A_X)
=\sqrt{\pi(X)}+
\frac{2\log\log X+2\kappa}{\sqrt{\pi(X)}}
+o\!\left(\frac1{\sqrt{\pi(X)}}\right).
\]

The different next-order scales are already visible at \(X=10^7\), where
\(\pi(X)=664579\). Kline reports \(r_+=817.6477\), while the full cover
adjacency gives \(\lambda_1=815.226460312\):

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
matrix
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
positive excess above \(\sqrt{\pi(X)}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
squared excess above \(\pi(X)\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Kline's \(\mathcal R_X\) & \(2.4305\) & \(3968.76\) \\
cover adjacency \(A_X\) & \(0.009311\) & \(15.1816\) \\
\end{longtable}
}

Asymptotically, Kline's squared excess has order
\(\sqrt{\pi(X)}\log\log X\), whereas the cover graph has squared excess
\(4\log\log X+4\kappa+o(1)\). These are expansions of different
operators, not competing estimates for one matrix. Together the results
form a natural sequence: the Redheffer radius \(\sqrt X\), its two-term
dominant spectrum, Kline's prime-sparse \(\sqrt{\pi(X)}\) spectrum, and
the constant-order squared expansion for the symmetric cover adjacency.
In the last case the correction is generated by the large-prime star
boundary and its first-return resolvents.

The proof uses weighted Schur tests and Weyl inequalities {[}11{]},
isolated eigenvalue perturbation {[}9,10{]}, the Feshbach--Schur
complement {[}12{]}, and the prime number theorem and Mertens estimates
{[}14{]}. Section 2 records the isolated-mode comparison. Sections 3--4
define the arithmetic graph and its large-prime star forest, Section 5
proves the sharp small-prime norm, and Sections 6--7 establish the
fixed-mode spectral comparison and localization. Section 8 derives and
evaluates the finite remainder. Section 9 proves the uniform
logarithmic-window form.

\section{2. A standard isolated-mode
comparison}\label{a-standard-isolated-mode-comparison}

We record the perturbative mechanism separately from its arithmetic
realization. It is a finite-dimensional form of standard
isolated-eigenvalue perturbation and the Feshbach--Schur map; see Kato
{[}10{]}, Davis--Kahan {[}9{]}, and Dusson--Sigal--Stamm {[}12{]}.

\subsection{Proposition 2.1 --- Vanishing first order forces second
order}\label{proposition-2.1-vanishing-first-order-forces-second-order}

Let \(L\) and \(H\) be Hermitian matrices on a finite-dimensional
Hilbert space. Suppose

\[
Lu=\mu u,\qquad \|u\|=1,
\]

\(\mu\) is a simple eigenvalue of \(L\), and, with \(Q=I-uu^*\),

\[
\operatorname{dist}\bigl(\mu,\sigma(QLQ)\bigr)\ge\gamma>0.
\]

If

\[
\langle u,Hu\rangle=0,
\qquad
\|H\|\le\frac{\gamma}{4},
\]

then the eigenvalue \(\lambda\) of \(L+H\) matched to \(\mu\) is simple
and satisfies

\[
|\lambda-\mu|
\le
2\frac{\|Hu\|^2}{\gamma}.
\]

If \(v\) is its unit eigenvector, with phase chosen so that
\(\langle u,v\rangle\ge0\), then

\[
\|v-u\|
\le
3\frac{\|Hu\|}{\gamma}.
\]

\subsubsection{Proof}\label{proof}

Let \(I=(\mu-\gamma/2,\mu+\gamma/2)\). The matrix \(L\) has exactly one
eigenvalue in \(I\), namely \(\mu\). Weyl's inequality places one
eigenvalue of \(L+H\) within \(\gamma/4\) of \(\mu\), while every other
eigenvalue remains at distance at least \(3\gamma/4\) from \(\mu\). Thus
\(L+H\) has exactly one eigenvalue in \(I\); this is the matched
eigenvalue \(\lambda\), and it is simple.

The orthogonal decomposition \(\mathbb Cu\oplus u^\perp\) gives

\[
L+H=
\begin{pmatrix}
\mu&b^*\\
b&C
\end{pmatrix},
\qquad
b=QHu,
\qquad
C=Q(L+H)Q.
\]

Weyl's inequality places the matched eigenvalue within \(\|H\|\) of
\(\mu\), while the spectrum of \(C\) lies within \(\|H\|\) of
\(\sigma(QLQ)\). Hence

\[
\operatorname{dist}\bigl(\lambda,\sigma(C)\bigr)
\ge\gamma-2\|H\|
\ge\frac{\gamma}{2}.
\]

The one-dimensional Schur complement is therefore exact:

\[
\lambda-\mu
=b^*(\lambda-C)^{-1}b.
\]

Since \(\|b\|\le\|Hu\|\), the eigenvalue estimate follows. Writing
\(v=\alpha u+w\), with \(w\perp u\), the lower block equation gives

\[
w=(\lambda-C)^{-1}b\,\alpha.
\]

Thus \(\|w\|/|\alpha|\le2\|Hu\|/\gamma\le1/2\). Normalization and the
chosen phase imply \(\|v-u\|\le3\|Hu\|/\gamma\). \(\square\)

In the arithmetic graph below, \(L\) is the large-prime star forest and
\(H\) is the small-prime adjacency. No small-prime edge has both
endpoints in the support of one star mode, so the graph-specific
identity

\[
\langle u_a,H_{S,X}u_a\rangle=0
\]

supplies the hypothesis that removes the first-order displacement.

\section{3. The finite prime-cover
graph}\label{the-finite-prime-cover-graph}

Put

\[
P_S=\prod_{p\in S}p,
\qquad
V_S(X)=\{n\le X:(n,P_S)=1\}.
\]

Write

\[
\pi_S(y)=\#\{p\le y:p\notin S\}.
\]

The graph \(G_{S,X}\) has vertex set \(V_S(X)\) and undirected edges

\[
n\longleftrightarrow np
\]

whenever \(p\notin S\) is prime and \(np\le X\). Let \(A_{S,X}\) be its
adjacency matrix. Every \(n\in V_S(X)\) factors entirely over primes
outside \(S\), so removing its prime factors gives a path to \(1\);
hence \(G_{S,X}\) is connected. The coloring

\[
n\longmapsto(-1)^{\Omega(n)}
\]

makes the graph bipartite, so its spectrum is symmetric about zero.

Split the adjacency at the radial square-root boundary:

\[
A_{S,X}=L_{S,X}+H_{S,X},
\]

where \(L_{S,X}\) contains prime labels \(p>\sqrt X\), and \(H_{S,X}\)
contains labels \(p\le\sqrt X\). For every positive integer \(n\),
define

\[
d_{S,X}(n)
=
\bigl(\pi_S(X/n)-\pi_S(\sqrt X)\bigr)_+,
\qquad (x)_+=\max\{x,0\}.
\]

\begin{figure}
\centering
\includegraphics[width=0.98\linewidth,height=\textheight,keepaspectratio,alt={The prime-cover graph G\_\{16\}. Solid edges have prime label p\textgreater4=\textbackslash sqrt\{16\} and form a disjoint star forest, with nonempty stars at 1, 2, and 3, shown shaded. Dashed edges have label p\textbackslash le 4. No dashed edge has both endpoints in one large-prime star.}]{fig-cover-split.pdf}
\caption{The prime-cover graph \(G_{16}\). Solid edges have prime label
\(p>4=\sqrt{16}\) and form a disjoint star forest, with nonempty stars
at \(1\), \(2\), and \(3\), shown shaded. Dashed edges have label
\(p\le 4\). No dashed edge has both endpoints in one large-prime
star.}\label{fig:cover-split}
\end{figure}

\section{4. The exact large-prime star
forest}\label{the-exact-large-prime-star-forest}

\subsection{Proposition 4.1}\label{proposition-4.1}

The graph with adjacency \(L_{S,X}\) is a disjoint union of stars. Its
nonempty star centered at \(n<\sqrt X\) has leaves

\[
\mathcal L_{n,X}
=
\{np:\sqrt X<p\le X/n,\ p\notin S\}
\]

and degree \(d_{S,X}(n)\). Its two nonzero eigenvalues are
\(\pm\sqrt{d_{S,X}(n)}\), with normalized eigenvectors

\[
u_{n,X}^{\pm}
=
\frac1{\sqrt2}
\left(
\delta_n
\pm
\frac1{\sqrt{d_{S,X}(n)}}
\sum_{m\in\mathcal L_{n,X}}\delta_m
\right).
\]

\subsubsection{Proof}\label{proof-1}

An edge labelled by \(p>\sqrt X\) has lower endpoint below \(\sqrt X\)
and upper endpoint above it. A number at most \(X\) cannot have two
distinct prime divisors exceeding \(\sqrt X\). Hence a large-prime leaf
has a unique center and cannot itself be a center. The components are
stars, and the spectral formulas are those of \(K_{1,d}\). \(\square\)

Because \(d_{S,X}(n)\) is nonincreasing in \(n\), the \(j\)-th positive
eigenvalue of \(L_{S,X}\) is \(\sqrt{d_{S,X}(a_j)}\) whenever this
degree is positive.

\section{5. The sharp norm of the small-prime
graph}\label{the-sharp-norm-of-the-small-prime-graph}

\subsection{Theorem 5.1}\label{theorem-5.1}

For every fixed finite \(S\),

\[
\|H_{S,X}\|
\asymp_S
\frac{X^{1/4}}{\sqrt{\log X}}.
\]

\subsubsection{Proof}\label{proof-2}

Write \(Y=\sqrt X\). The principal subgraph on

\[
\{1\}\cup\{p\le Y:p\notin S\}
\]

is \(K_{1,\pi_S(Y)}\). Therefore

\[
\|H_{S,X}\|
\ge\sqrt{\pi_S(Y)}
\asymp \frac{X^{1/4}}{\sqrt{\log X}}.
\]

For the upper bound, take the positive weight
\(w_\theta(n)=n^{-\theta}\). The weighted Schur row ratio is

\[
\frac{(H_{S,X}w_\theta)(n)}{w_\theta(n)}
\le
\sum_{p\le Y}p^{-\theta}
+
\sum_{\substack{p\mid n\\p\le Y}}p^\theta.
\]

Uniformly for \(\theta\) in a fixed neighborhood of \(1/2\), partial
summation and the Chebyshev bound give

\[
\sum_{p\le Y}p^{-\theta}
\ll\frac{Y^{1-\theta}}{\log Y}.
\]

In the incoming sum, prime divisors at most \(Y^{1/2}\) contribute at
most

\[
2\log_2Y\,Y^{\theta/2}=o(Y^\theta).
\]

At most three distinct prime divisors of \(n\le Y^2\) exceed
\(Y^{1/2}\); four would have product greater than \(Y^2\). Hence

\[
\sum_{\substack{p\mid n\\Y^{1/2}<p\le Y}}p^\theta
\le 3Y^\theta,
\]

so the incoming sum is \(O(Y^\theta)\). With

\[
\theta
=
\frac12-\frac{\log\log Y}{2\log Y},
\]

both bounds have order \(Y^{1/2}/\sqrt{\log Y}\). The weighted Schur
test proves the upper bound. \(\square\)

The dependence of \(\theta\) on \(X\) is essential to this proof. The
fixed choice \(\theta=1/2\) loses the factor \(\sqrt{\log X}\).

\section{6. Extreme eigenvalues and
localization}\label{extreme-eigenvalues-and-localization}

Weyl's inequality immediately gives, whenever \(d_{S,X}(a_j)>0\),

\[
\left|
\lambda_j(A_{S,X})-\sqrt{d_{S,X}(a_j)}
\right|
\le\|H_{S,X}\|
\ll\frac{X^{1/4}}{\sqrt{\log X}}.
\]

For fixed \(j\), the prime number theorem gives

\[
d_{S,X}(a_j)
\sim\frac{X}{a_j\log X}.
\]

The distinct fixed-center star eigenvalues are therefore eventually
simple and separated by

\[
\gamma_{j,X}\asymp_{S,j}\sqrt{X/\log X}.
\]

In the form \(\sin\angle(v_{j,X}^{+},u_{a_j,X}^{+})
\le \|H_{S,X}\|/\gamma_{j,X}\), Davis--Kahan and Theorem 5.1 give the
eigenvector estimate

\[
\|v_{j,X}^{+}-u_{a_j,X}^{+}\|_2
=O_{S,j}(X^{-1/4}).
\]

Let \(J\delta_n=(-1)^{\Omega(n)}\delta_n\). Then \(JA_{S,X}J=-A_{S,X}\).
After fixing the sign of \(v_{j,X}^{+}\) as above, put

\[
v_{j,X}^{-}=(-1)^{\Omega(a_j)}Jv_{j,X}^{+}.
\]

It is a unit eigenvector of eigenvalue \(-\lambda_j(A_{S,X})\), and

\[
\|v_{j,X}^{-}-u_{a_j,X}^{-}\|_2
=O_{S,j}(X^{-1/4}).
\]

\subsection{Corollary 6.1 --- Hybrid hub--shell
localization}\label{corollary-6.1-hybrid-hubshell-localization}

For each fixed \(j\) and either sign,

\[
\boxed{
\|v_{j,X}^{\pm}\|_\infty
=\frac1{\sqrt2}+O_{S,j}(X^{-1/4})
}
\]

and, with

\[
\operatorname{IPR}(v)=\sum_n|v(n)|^4,
\]

\[
\boxed{
\operatorname{IPR}(v_{j,X}^{\pm})
=\frac14+O_{S,j}(X^{-1/4}).
}
\]

If \(P_{a_j,X}\) is the coordinate projection onto
\(\{a_j\}\cup\mathcal L_{a_j,X}\), then

\[
\boxed{
\|(I-P_{a_j,X})v_{j,X}^{\pm}\|_2^2
=O_{S,j}(X^{-1/2}).
}
\]

\subsubsection{Proof}\label{proof-3}

Put \(d=d_{S,X}(a_j)\). The exact star mode satisfies

\[
\|u_{a_j,X}^{\pm}\|_\infty=\frac1{\sqrt2},
\qquad
\operatorname{IPR}(u_{a_j,X}^{\pm})
=\frac14+\frac1{4d}.
\]

For unit vectors \(x,y\), the reverse triangle inequality gives

\[
|\|x\|_4-\|y\|_4|
\le\|x-y\|_4
\le\|x-y\|_2.
\]

Since \(\|x\|_4,\|y\|_4\le1\), it follows that

\[
|\|x\|_4^4-\|y\|_4^4|
\le4\|x-y\|_2.
\]

The first two claims now follow from the paired localization estimates
and \(d^{-1}=O_{S,j}(\log X/X)\). The exact star mode vanishes off the
star, so the squared off-star mass is at most
\(\|v_{j,X}^{\pm}-u_{a_j,X}^{\pm}\|_2^2\). \(\square\)

The limit \(\operatorname{IPR}(v_{j,X}^{\pm})\to1/4\) describes a hybrid
profile: asymptotically half the mass lies at the centre, while the
other half is spread coherently over an expanding large-prime shell.
Figure~\ref{fig:star-mode} shows the unperturbed profile on the star at
\(1\) in \(G_{16}\).

\begin{figure}
\centering
\includegraphics[width=0.52\linewidth,height=\textheight,keepaspectratio,alt={The positive unit mode of the large-prime star at 1 in G\_\{16\}, of degree d=4. Half the \textbackslash ell\^{}2 mass sits at the centre; the remaining half is spread equally over the four leaves.}]{fig-star-mode.pdf}
\caption{The positive unit mode of the large-prime star at \(1\) in
\(G_{16}\), of degree \(d=4\). Half the \(\ell^2\) mass sits at the
centre; the remaining half is spread equally over the four
leaves.}\label{fig:star-mode}
\end{figure}

\subsection{Corollary 6.2 --- Centre--shell adjacency
evolution}\label{corollary-6.2-centreshell-adjacency-evolution}

Define the normalized shell state

\[
\psi_{a_j,X}
=\frac1{\sqrt{d_{S,X}(a_j)}}
\sum_{m\in\mathcal L_{a_j,X}}\delta_m.
\]

Then, for every fixed \(j\),

\[
\boxed{
\sup_{t\in\mathbb R}
\left\|
e^{-itA_{S,X}}\delta_{a_j}
-\cos(\lambda_jt)\delta_{a_j}
+i\sin(\lambda_jt)\psi_{a_j,X}
\right\|_2
=O_{S,j}(X^{-1/4}),
}
\]

where \(\lambda_j=\lambda_j(A_{S,X})\). Consequently,

\[
\sup_{t\in\mathbb R}
\|(I-P_{a_j,X})e^{-itA_{S,X}}\delta_{a_j}\|_2^2
=O_{S,j}(X^{-1/2}),
\]

and

\[
\lim_{T\to\infty}\frac1T\int_0^T
\left|
\langle\delta_{a_j},e^{-itA_{S,X}}\delta_{a_j}\rangle
\right|^2dt
=\frac12+O_{S,j}(X^{-1/4}).
\]

\subsubsection{Proof}\label{proof-4}

Write \(u^\pm=u_{a_j,X}^{\pm}\), \(v^\pm=v_{j,X}^{\pm}\), and
\(\varepsilon_X=\max_\pm\|v^\pm-u^\pm\|_2\). Since

\[
\delta_{a_j}=\frac{u^++u^-}{\sqrt2},
\qquad
\psi_{a_j,X}=\frac{u^+-u^-}{\sqrt2},
\]

the vector \(w=(v^++v^-)/\sqrt2\) satisfies
\(\|w-\delta_{a_j}\|_2\le\sqrt2\,\varepsilon_X\). Moreover,

\[
e^{-itA_{S,X}}w
=\frac{e^{-it\lambda_j}v^++e^{it\lambda_j}v^-}{\sqrt2}.
\]

Replacing \(v^\pm\) by \(u^\pm\) and using unitarity gives, uniformly in
\(t\),

\[
\left\|
e^{-itA_{S,X}}\delta_{a_j}
-\cos(\lambda_jt)\delta_{a_j}
+i\sin(\lambda_jt)\psi_{a_j,X}
\right\|_2
\le2\sqrt2\,\varepsilon_X.
\]

The confinement estimate follows because the comparison state is
supported on the star. Taking its inner product with \(\delta_{a_j}\),
squaring, and averaging \(\cos^2(\lambda_jt)\) proves the last
assertion. \(\square\)

The global norm bound is not the correct scale for the fixed eigenvalue
displacement. The next section identifies the exact cancellation that
removes its first-order contribution.

\section{7. Second-order spectral
readout}\label{second-order-spectral-readout}

\subsection{Lemma 7.1}\label{lemma-7.1}

For fixed \(j\), put

\[
\mu_{j,X}=\sqrt{d_{S,X}(a_j)},
\qquad
u=u_{a_j,X}^{+}.
\]

Then

\[
\langle u,H_{S,X}u\rangle=0
\]

and

\[
\|H_{S,X}u\|_2^2
=O_{S,j}\!\left(\frac{\sqrt X}{\log X}\right).
\]

\subsubsection{Proof}\label{proof-5}

No small-prime edge joins two vertices in the support of \(u\). The
center \(a_j\) and a leaf \(a_jp\) differ by \(p>\sqrt X\), while two
distinct leaves are incomparable. This proves the first identity.

Unique factorization also implies that distinct support vertices have
disjoint \(H_{S,X}\)-neighbor sets. Consequently,

\[
\|H_{S,X}u\|_2^2
=
\frac12\deg_H(a_j)
+
\frac1{2d_{S,X}(a_j)}
\sum_{\sqrt X<p\le X/a_j}\deg_H(a_jp).
\]

For fixed \(a_j\),

\[
\deg_H(a_j)
=O_{S,j}(\sqrt X/\log X)
\]

and

\[
\deg_H(a_jp)
\le
\pi_S(X/(a_jp))+O_{S,j}(1).
\]

The crude estimates \(\pi(y)\le y\) and \[
\sum_{\sqrt X<n\le X/a_j}\frac1n=O(\log X)
\] give \[
\sum_{\sqrt X<p\le X/a_j}\pi_S(X/(a_jp))
=O_j(X\log X).
\] Since \(d_{S,X}(a_j)\asymp X/\log X\), the normalized leaf term is
\(O_{S,j}((\log X)^2)\), which is lower order than \(\sqrt X/\log X\).
This crude estimate is used only with \(j\) fixed; Lemma 9.1 supplies
the uniform residual identity for varying centres. \(\square\)

\subsection{Theorem 7.2}\label{theorem-7.2}

For every fixed \(j\),

\[
\left|
\lambda_j(A_{S,X})-\sqrt{d_{S,X}(a_j)}
\right|
=O_{S,j}\!\left(\frac1{\sqrt{\log X}}\right).
\]

Equivalently,

\[
\boxed{
\lambda_j(A_{S,X})^2
=
\pi_S(X/a_j)
+
O_{S,j}\!\left(\frac{\sqrt X}{\log X}\right).
}
\]

\subsubsection{Proof}\label{proof-6}

The Rayleigh quotient of \(A_{S,X}\) at \(u\) is \(\mu_{j,X}\), since
the first-order term in Lemma 7.1 vanishes. The spectral gap for the
corresponding star eigenvalue is \(\gamma_{j,X}\asymp\sqrt{X/\log X}\),
while \(\|H_{S,X}\|=o(\gamma_{j,X})\).

For completeness, decompose \[
\ell^2(V_S(X))=\mathbb Cu\oplus u^\perp
\] and write the eigenvalue equation in blocks. The lower block gives \[
v
=
\bigl(\lambda-QA_{S,X}Q\bigr)^{-1}QH_{S,X}u\,\alpha,
\] where \(Q=I-uu^*\). Substitution into the upper block yields \[
\lambda-\mu_{j,X}
=
\left\langle
H_{S,X}u,\,
Q\bigl(\lambda-QA_{S,X}Q\bigr)^{-1}QH_{S,X}u
\right\rangle.
\] For large \(X\), the inverse has norm \(O(\gamma_{j,X}^{-1})\). For
\(j\ge2\) this is a two-sided separation statement: the compressed
operator \(QA_{S,X}Q\) still contains the larger star modes, which lie
above \(\mu_{j,X}\), so the bound uses the star gaps together with
\(\|H_{S,X}\|=o(\gamma_{j,X})\) rather than a Neumann series below the
spectrum. Lemma 7.1 therefore gives \[
|\lambda-\mu_{j,X}|
\ll
\frac{\sqrt X/\log X}{\sqrt{X/\log X}}
=
\frac1{\sqrt{\log X}}.
\]

Finally, \[
\lambda_j^2
=
d_{S,X}(a_j)+O_{S,j}(\sqrt X/\log X),
\] and \(\pi_S(\sqrt X)=O_S(\sqrt X/\log X)\). \(\square\)

\subsection{Theorem 7.3 --- Fixed-mode displacement
asymptotics}\label{theorem-7.3-fixed-mode-displacement-asymptotics}

For every fixed finite deletion set \(S\) and fixed index \(j\),

\[
\boxed{
\lambda_j(A_{S,X})
-\sqrt{\pi_S(X/a_j)-\pi_S(\sqrt X)}
\sim\frac{\sqrt{a_j}}{\sqrt{\log X}}.
}
\]

\subsubsection{Proof}\label{proof-7}

Put \(Y=\sqrt X\), take \(m=j\), let \(P\) project onto the union of the
first \(m\) complete large-prime star components, and put \(Q=I-P\).
Relative to this boundary/interior decomposition,

\[
A_{S,X}
=
\begin{pmatrix}
L_{m,X}+R_{m,X}&K_{m,X}^*\\
K_{m,X}&C_{m,X}
\end{pmatrix}.
\]

Here \(L_{m,X}\) is the direct sum of the exact stars, while \(R_{m,X}\)
contains small-prime edges internal to the boundary. If a small-prime
edge joins two tagged boundary vertices, unique factorization forces
their large-prime tags to agree. Consequently \(R_{m,X}\) is a direct
sum of compressions of one fixed graph on \(a_1,\ldots,a_m\), and

\[
\|R_{m,X}\|=O_{S,m}(1),
\qquad
\langle u_{i,X},R_{m,X}u_{i,X}\rangle=0.
\]

The complement begins at centre \(a_{m+1}\); in particular, every larger
star mode \(a_1,\ldots,a_{j-1}\) has been placed in the boundary rather
than left in \(C_{m,X}\). Theorem 5.1 and the PNT give, for some fixed
\(\rho<1\),

\[
\|C_{m,X}\|\le\rho\mu_{j,X},
\qquad
\mu_{j,X}=\sqrt{d_{S,X}(a_j)}.
\]

For \(z>\|C_{m,X}\|\), define

\[
\Sigma_{m,X}(z)
=K_{m,X}^*(z-C_{m,X})^{-1}K_{m,X}
=\sum_{r\ge0}z^{-r-1}K_{m,X}^*C_{m,X}^rK_{m,X}.
\]

Since \(\|K_{m,X}\|\le\|H_{S,X}\|\), the self-energy has norm
\(O_{S,j,m}(1/\sqrt{\log X})\). The fixed boundary star eigenvalues are
separated from \(\mu_{j,X}\) by \(\asymp_{S,j,m}\sqrt{X/\log X}\).
Applying the one-dimensional Feshbach reduction inside the boundary,
using the zero diagonal of \(R_{m,X}\), yields

\[
\lambda_j-\mu_{j,X}
=\langle u_{j,X},
\Sigma_{m,X}(\mu_{j,X})u_{j,X}\rangle
+o_{S,j}(1/\sqrt{\log X}).
\]

Indeed, boundary-mode mixing contributes \(O_{S,j,m}(\sqrt{\log X/X})\),
and the resolvent identity replaces \(\lambda_j\) by \(\mu_{j,X}\) with
still smaller error.

Put \(b_{j,X}=K_{m,X}u_{j,X}\). The exact residual calculation of Lemma
7.1, followed by removal of the bounded boundary component, gives

\[
\|b_{j,X}\|_2^2
=\frac12\pi_S(Y)+O_{S,j}((\log X)^2)
\sim\frac{\sqrt X}{\log X}.
\]

Indeed, the centre coordinate of \(u_{j,X}\) has squared mass \(1/2\)
and has \(\pi_S(Y)+O_{S,j}(1)\) small-prime neighbours. This contributes
\(\tfrac12\pi_S(Y)+O_{S,j}(1)\). The normalized large-prime leaves
contribute \(O_{S,j}((\log X)^2)\) by Lemma 7.1, and removing the finite
boundary changes only the stated error.

We next bound longer excursions. Write \(f=H_{S,X}u_{j,X}\), and split
the complement again into its large-prime and small-prime parts. Because
\(P\) is a union of complete \(L_{S,X}\)-star components, it commutes
with \(L_{S,X}\), and so does \(Q=I-P\). Since \(b_{j,X}=Qf\), this
gives

\[
QL_{S,X}Qb_{j,X}=QL_{S,X}f,
\qquad
\|QL_{S,X}Qb_{j,X}\|\le\|L_{S,X}f\|,
\qquad
\|QH_{S,X}Qb_{j,X}\|\le\|H_{S,X}\|\|f\|.
\]

On the large-prime star centered at \(c\),

\[
\|(L_{S,X}f)|_{\{c\}\cup\mathcal L(c)}\|^2
=\left|\sum_{v\in\mathcal L(c)}f(v)\right|^2
+d_{S,X}(c)|f(c)|^2.
\]

The center exits have forms \(a_jq\) and \(a_j/q\); the leaf exits have
forms \(a_jpq\) and \((a_j/q)p\). Using

\[
d_{S,X}(c)\ll_S\frac{X}{c\log X},
\qquad
\sum_{q\le Y}\frac1q=O(\log\log X),
\qquad
\sum_q\frac1{q^2}<\infty,
\]

and \(d_{S,X}(a_j)\asymp_{S,j}X/\log X\), direct grouping by the exit
prime gives the following bound. For an up-exit \(q\), the centre
\(a_jq\) and all vertices \(a_jpq\) lie in the large-prime star centred
at \(a_jq\). The finitely many down-exits \(q\mid a_j\) similarly lie in
the star centred at \(a_j/q\). Distinct exit primes give disjoint stars:
an equality \(a_jqp=a_jq'p'\), with \(p,p'>Y\) and \(q,q'\le Y\), forces
\(q=q'\) and \(p=p'\) by unique factorization; an up/down equality
\(a_jqp=(a_j/r)p'\), with \(r\mid a_j\) prime, would give \(rqp=p'\),
which is impossible; and a down/down equality reduces to \(r'p=rp'\),
forcing \(r=r'\) and \(p=p'\). Moreover,

\[
d_{S,X}(a_jq)\ll_{S,j}\frac{d_{S,X}(a_j)}q
\]

uniformly for \(q\le Y\). Consequently,

\[
\sum_{q\le Y}d_{S,X}(a_jq)
\ll_{S,j}d_{S,X}(a_j)\sum_{q\le Y}\frac1q,
\]

and

\[
\sum_{q\le Y}\frac{d_{S,X}(a_jq)^2}{d_{S,X}(a_j)}
\ll_{S,j}d_{S,X}(a_j)\sum_q\frac1{q^2}.
\]

The finitely many down-exit stars contribute \(O_{S,j}(d_{S,X}(a_j))\).
Therefore

\[
\sum_{q\le Y}
\left(d_{S,X}(a_jq)+
\frac{d_{S,X}(a_jq)^2}{d_{S,X}(a_j)}\right)
+O_{S,j}(d_{S,X}(a_j))
\ll_{S,j}d_{S,X}(a_j)\log\log X.
\]

The preceding star identity therefore gives

\[
\|C_{m,X}b_{j,X}\|_2^2
=O_{S,j,m}\!\left(\frac{X\log\log X}{\log X}\right).
\]

Since \(\|C_{m,X}\|/\mu_{j,X}\le\rho<1\), the positive-length Neumann
tail is at most

\[
\frac{\|b_{j,X}\|_2\,\|C_{m,X}b_{j,X}\|_2}
{\mu_{j,X}^2(1-\rho)}
=O_{S,j}\!\left(X^{-1/4}\sqrt{\log\log X}\right)
=o_{S,j}(1/\sqrt{\log X}).
\]

The zero-step first return is therefore the full leading term. Finally,

\[
\frac{\|b_{j,X}\|_2^2}{\mu_{j,X}}
\sim
\frac{\sqrt X/\log X}{\sqrt{X/(a_j\log X)}}
=\frac{\sqrt{a_j}}{\sqrt{\log X}},
\]

which proves the theorem. \(\square\)

\subsection{Corollary 7.4 --- Spectral readout
consequence}\label{corollary-7.4-spectral-readout-consequence}

For every fixed finite deletion set \(S\) and fixed \(j\),

\[
\boxed{
\lambda_j(A_{S,X})^2
=\pi_S(X/a_j)+o_{S,j}\!\left(\frac{\sqrt X}{\log X}\right).
}
\]

\subsubsection{Proof}\label{proof-8}

Write \(\lambda_j=\mu_{j,X}+\Delta_{j,X}\). Theorem 7.3 and the PNT give

\[
2\mu_{j,X}\Delta_{j,X}
=\left(2+o_{S,j}(1)\right)\frac{\sqrt X}{\log X}
=\pi_S(\sqrt X)+o_S(\sqrt X/\log X).
\]

Since \(\Delta_{j,X}^2=o(\sqrt X/\log X)\), expanding the square proves
the claim. The cancellation is universal in fixed \(j\): the factor
\(\sqrt{a_j}\) in the displacement cancels the factor \(a_j^{-1/2}\) in
the star scale. \(\square\)

\section{8. The explicit fixed-mode
remainder}\label{the-explicit-fixed-mode-remainder}

The cancellation in the preceding readout can be continued one layer
further for every fixed mode. A single-star boundary at \(a=a_j\) is
enough: larger stars remain in the interior and are controlled by
two-sided gaps. Write \(Y=\sqrt X\) and \(d_c=d_{S,X}(c)\). Put
\(\mu=\sqrt{d_a}\) and

\[
r_{q,X}=\frac{d_{aq}}{d_a}
\qquad(q\notin S,\ q\le Y\text{ prime}),
\qquad
s_{q,X}=\frac{d_{a/q}}{d_a}
\qquad(q\mid a,\ q\text{ prime}).
\]

\subsection{Proposition 8.1 --- First-exit
decomposition}\label{proposition-8.1-first-exit-decomposition}

Let \(u\) be the positive unit mode of the large-prime star at \(a\),
let \(\mathcal B=\{a\}\cup\{ap:Y<p\le X/a\}\) be its support, and put
\(b=Ku\) for the off-diagonal block \(K\) from \(\mathcal B\) to its
complement. Every small-prime exit from the centre has the form \(aq\)
or \(a/q\); every exit from a leaf \(ap\) has the form \(apq\) or
\((a/q)p\). Unique factorization makes these vertices pairwise distinct
and exhausts the support of \(b\):

\[
b
=
\Bigl(\bigoplus_{q\le Y,\ q\notin S}b_{aq}\Bigr)
\oplus
\Bigl(\bigoplus_{\substack{q\mid a\\q\text{ prime}}}b_{a/q}\Bigr),
\]

\[
b_{aq}
=\frac1{\sqrt2}\delta_{aq}
+\frac1{\sqrt{2d_a}}\sum_{Y<p\le X/(aq)}\delta_{aqp},
\qquad
b_{a/q}
=\frac1{\sqrt2}\delta_{a/q}
+\frac1{\sqrt{2d_a}}\sum_{Y<p\le X/a}\delta_{(a/q)p}.
\]

The up-vector \(b_{aq}\) occupies the full leaf set of the star at
\(aq\). The down-vector occupies only the leaves \(p\le X/a\) of the
strictly larger star at \(a/q\). Each distinct prime divisor \(q\mid a\)
supplies one down-star, independently of its multiplicity in \(a\).
Figure~\ref{fig:first-exit} records the two exit types.

\begin{figure}
\centering
\includegraphics[width=0.82\linewidth,height=\textheight,keepaspectratio,alt={First exits from the large-prime star at a centre a. Solid edges are large-prime star edges. Dashed edges are small-prime steps: the centre exits to aq, or to a/q when q\textbackslash mid a, while a leaf ap exits to aqp or (a/q)p. Unique factorization makes these vertices distinct.}]{fig-first-exit.pdf}
\caption{First exits from the large-prime star at a centre \(a\). Solid
edges are large-prime star edges. Dashed edges are small-prime steps:
the centre exits to \(aq\), or to \(a/q\) when \(q\mid a\), while a leaf
\(ap\) exits to \(aqp\) or \((a/q)p\). Unique factorization makes these
vertices distinct.}\label{fig:first-exit}
\end{figure}

\FloatBarrier

\subsection{Lemma 8.2 --- Up-star and down-star
identities}\label{lemma-8.2-up-star-and-down-star-identities}

With \(r=d_{aq}/d_a<1\),

\[
2\mu\,\langle b_{aq},(\mu-L_{aq})^{-1}b_{aq}\rangle
=\frac{1+3r}{1-r}
=1+\frac{4r}{1-r}.
\]

If \(r=0\), the star is the isolated center and this identity is simply
\(1=1\). Thus the normalized-leaf calculation in the proof may assume
\(r>0\).

With \(c=a/q\), \(s=d_c/d_a>1\), and \(\psi\) the normalized symmetric
leaf vector of the star at \(c\), the leaf part of \(b_{a/q}\) has a
component \(\sqrt{1/(2s)}\) along \(\psi\) and a kernel component of
squared mass \((s-1)/(2s)\). The two-dimensional resolvent together with
the kernel contribution \(1/\mu\) gives

\[
2\mu\,\langle b_{a/q},(\mu-L_{a/q})^{-1}b_{a/q}\rangle
=\frac{5-s}{1-s}.
\]

This quantity is negative for \(1<s<5\), zero for \(s=5\), and positive
for \(s>5\); no uniform sign assertion is used below. As \(X\to\infty\),
\(s_{q,X}\to q\) and the term tends to \((q-5)/(q-1)\).

\subsubsection{Proof}\label{proof-9}

On the centre / normalized-leaf basis the up-star is the matrix with
off-diagonal entry \(\mu\sqrt{r}\), while \(b_{aq}\) has coordinates
\(2^{-1/2}(1,\sqrt{r})\). Direct inversion of \(\mu I-L_{aq}\) yields
the first identity. For the down-star,
\(\mu I-L_c=\mu\begin{pmatrix}1&-\sqrt{s}\\-\sqrt{s}&1\end{pmatrix}\),
so \[
(\mu-L_c)^{-1}
=\frac1{\mu(1-s)}
\begin{pmatrix}1&\sqrt{s}\\\sqrt{s}&1\end{pmatrix}
\] on \(\operatorname{span}\{\delta_c,\psi\}\). The two-dimensional
quadratic form is \((3s+1)/(2\mu s(1-s))\). The kernel contributes
\((s-1)/(2s\mu)\). Multiplying by \(2\mu\) and simplifying gives
\((5-s)/(1-s)\). \(\square\)

Summing the leading \(1\) in the up-star identity over allowed
\(q\le Y\) produces exactly \(\pi_S(Y)\). On the compressed direct sum
\(L_U=\bigoplus L_c\) over the centres of Proposition 8.1 one therefore
has \[
2\mu\,\langle b,(\mu-L_U)^{-1}b\rangle-\pi_S(Y)
=4\sum_{\substack{q\le Y\\q\notin S}}\frac{r_{q,X}}{1-r_{q,X}}
+\sum_{\substack{q\mid a\\q\text{ prime}}}\frac{5-s_{q,X}}{1-s_{q,X}}.
\] This identity is for the compressed direct sum only.

\subsection{Lemma 8.3 --- Two-sided interior
separation}\label{lemma-8.3-two-sided-interior-separation}

Relative to \(\ell^2(\mathcal B)\oplus\ell^2(\mathcal B^c)\), write \[
A_{S,X}
=
\begin{pmatrix}L_B&K^*\\K&C\end{pmatrix},
\] so that \(L_Bu=\mu u\) and \(b=Ku\). All edges leaving \(\mathcal B\)
carry small-prime labels, hence \(\|K\|\ll_S X^{1/4}/\sqrt{\log X}\).
There is \(\delta_{S,j}>0\) such that, for all large \(X\),

\[
\operatorname{dist}\bigl(\mu,\sigma(C)\bigr)\ge\delta_{S,j}\,\mu,
\qquad
\operatorname{dist}\bigl(\lambda_j,\sigma(C)\bigr)\ge\tfrac12\delta_{S,j}\,\mu.
\]

\subsubsection{Proof}\label{proof-10}

Write \(C=L_C+H_C\), where \(L_C\) is the star forest with the
\(a\)-star deleted. The spectrum of \(L_C\) is
\(\{\pm\sqrt{d_c}:c\ne a\}\cup\{0\}\). For allowed \(c>a\),
\(d_c\le d_{a'}=(a/a'+o(1))d_a\) with \(a'\) the least allowed integer
exceeding \(a\). For the finitely many allowed \(c<a\),
\(d_c=(a/c+o(1))d_a\ge(1+\varepsilon_j)d_a\). Hence every \(\sqrt{d_c}\)
with \(c\ne a\) is separated from \(\mu\) by a fixed positive multiple
of \(\mu\), while \(0\) and \(-\sqrt{d_c}\) are at distance at least
\(\mu\). Weyl's inequality moves each eigenvalue of \(C\) by at most
\(\|H_{S,X}\|=o(\mu)\). The bound for \(\lambda_j\) follows from Theorem
7.2. \(\square\)

No positivity is available for \(j\ge2\): the interior contains the
stars \(a_1,\ldots,a_{j-1}\), whose eigenvalues exceed \(\mu\).

\subsection{Lemma 8.4 --- Squared-eigenvalue
reassembly}\label{lemma-8.4-squared-eigenvalue-reassembly}

\[
\lambda_j(A_{S,X})^2-\pi_S(X/a)
=2\mu\,\langle b,(\mu-C)^{-1}b\rangle
-\pi_S(Y)+O_{S,j}(1/\log X).
\]

\subsubsection{Proof}\label{proof-11}

Since \(\lambda_j\notin\sigma(C)\), the Feshbach reduction is exact:
\(\lambda_j\) is an eigenvalue of \(L_B+\Sigma(\lambda_j)\) on
\(\ell^2(\mathcal B)\), where \(\Sigma(\lambda)=K^*(\lambda-C)^{-1}K\).
Lemma 8.3 gives \(\|\Sigma(\lambda)\|=O_{S,j}(1/\sqrt{\log X})\) for
\(|\lambda-\mu|\le1\). The spectrum of \(L_B\) is \(\{\mu,0,-\mu\}\)
with \(\mu\) simple, so \[
\lambda_j-\mu
=\langle u,\Sigma(\lambda_j)u\rangle
+O\bigl(\|\Sigma\|^2/\mu\bigr)
=\langle b,(\lambda_j-C)^{-1}b\rangle
+O_{S,j}\bigl(1/\sqrt{X\log X}\bigr).
\] The first resolvent identity replaces \(\lambda_j\) by \(\mu\) at the
same scale, because \(\|b\|^2=O_{S,j}(\sqrt X/\log X)\) and both
resolvents have norm \(O_{S,j}(1/\mu)\). Squaring, using
\(\mu^2=\pi_S(X/a)-\pi_S(Y)\) and
\(\lambda_j-\mu=O_{S,j}(1/\sqrt{\log X})\), produces the displayed
error. \(\square\)

\subsection{Lemma 8.5 --- Star-union
compression}\label{lemma-8.5-star-union-compression}

Let \(U\) be the span of the full stars centred at
\(\{aq:q\le Y,\ q\notin S\}\cup
\{a/q:q\mid a,\ q\text{ prime}\}\), isolated centres included, and let
\(W=U^\perp\) inside the interior. Then \[
C
=
\begin{pmatrix}L_U&J^*\\J&C_W\end{pmatrix},
\qquad
L_U=\bigoplus_c L_c,
\qquad
b=\bigoplus_c b_c\in U,
\] \(J\) is a subblock of \(H_{S,X}\), and
\(\operatorname{dist}(\mu,\sigma(C_W))\ge\delta'_{S,j}\mu\) for some
fixed \(\delta'_{S,j}>0\) and all large \(X\).

\subsubsection{Proof}\label{proof-12}

Proposition 8.1 gives \(b\in U\). The compression of \(C\) to \(U\)
equals \(L_U\). To see this, write every vertex of \(U\) either as a
listed centre \(c\), or as \(cp\) with \(p>Y\). A small-prime edge
between two centres would require \(c_2=c_1\ell\) for a prime
\(\ell\le Y\). Comparing the possibilities \(c=aq\) and \(c=a/r\) forces
a prime to equal a product of two primes. A centre-leaf edge would
require \(c_1\ell=c_2p\); for fixed \(a\) and large \(X\), the large
prime \(p>Y\) would then divide \(c_1\ell\), whose prime factors are all
at most \(Y\), which is impossible. Finally, a leaf-leaf edge would give
\(c_1p_1\ell=c_2p_2\). If \(p_1\ne p_2\), unique factorization forces
one large prime to divide the small-prime side; if \(p_1=p_2\), it
reduces to the excluded centre-centre case. Thus no small-prime edge
joins two vertices of \(U\). Large-prime edges inside \(U\) beyond the
star edges are impossible because a large-prime leaf has a unique
centre. Every \(U\)-to-\(W\) edge therefore carries a small-prime label.

For the gap, write \(C_W=L_W+H_W\) on the remaining centres. Those
centres are a fixed ratio away from \(a\), so the argument of Lemma 8.3
applies, and \(\|H_W\|\le\|H_{S,X}\|=o(\mu)\). \(\square\)

\subsection{Lemma 8.6 --- Quadratic-form
replacement}\label{lemma-8.6-quadratic-form-replacement}

\[
\langle b,(\mu-C)^{-1}b\rangle
=\sum_c\langle b_c,(\mu-L_c)^{-1}b_c\rangle
+O_{S,j}\bigl(1/\sqrt{X\log X}\bigr).
\]

\subsubsection{Proof}\label{proof-13}

Lemma 8.5 makes the Schur complement exact: \[
\langle b,(\mu-C)^{-1}b\rangle
=\langle b,(\mu-L_U-T)^{-1}b\rangle,
\qquad
T=J^*(\mu-C_W)^{-1}J,
\] with \(\|T\|=O_{S,j}(1/\sqrt{\log X})\). Put \(R_U=(\mu-L_U)^{-1}\).
Chebyshev gives \(r_{q,X}\ll_S1/q\). Choose a finite prime cutoff so the
tail is below \(1/2\); on the remaining finitely many primes the PNT
limit \(r_{q,X}\to1/q\) supplies a common constant \(\rho_S<1\). Inside
\(U\), up-stars are separated from \(\mu\) by
\(\mu(1-\sqrt{r_{q,X}})\ge(1-\sqrt{\rho_S})\mu\) with
\(\sup_q r_{q,X}\le\rho_S<1\), down-stars by
\(\mu(\sqrt{s_{q,X}}-1)\ge(\sqrt2-1+o(1))\mu\), and the kernel and
negative branches by \(\mu\). Hence \(\|R_U\|=O_{S,j}(1/\mu)\). Also \[
\|b\|^2
=\tfrac12\pi_S(Y)+\tfrac12\sum_q r_{q,X}+\omega(a)
=O_{S,j}(\sqrt X/\log X).
\]

For each up-star, direct inversion gives

\[
\|R_Ub_{aq}\|^2
=\frac{1+6r_{q,X}+r_{q,X}^2}
{2\mu^2(1-r_{q,X})^2}
=O_{S,j}(\mu^{-2}).
\]

The finitely many down-stars satisfy the same bound. Summing the
\(\pi_S(Y)\) up-stars therefore gives \[
\|R_Ub\|^2
=O_{S,j}\!\left(\frac{\pi_S(Y)}{\mu^2}\right)
=O_{S,j}(X^{-1/2}).
\]

Moreover, after decreasing the limiting gap if necessary, \[
\operatorname{dist}(\mu,\sigma(L_U+T))
\ge \delta_{U,S,j}\mu-\|T\|\gg_{S,j}\mu,
\qquad
\delta_{U,S,j}
=\tfrac12\min\{1-\sqrt{\rho_S},\sqrt2-1,1\}>0.
\] In particular, \(\|R_UT\|=o(1)\), so \(\|R_UT\|<1/2\) for all
sufficiently large \(X\). The resolvent identity is

\[
(\mu-L_U-T)^{-1}-R_U
=R_UT(\mu-L_U-T)^{-1},
\]

and

\[
(\mu-L_U-T)^{-1}=(I-R_UT)^{-1}R_U.
\]

Consequently,

\[
\left|
\langle b,(\mu-L_U-T)^{-1}b\rangle-\langle b,R_Ub\rangle
\right|
\le 2\|T\|\,\|R_Ub\|^2
=O_{S,j}(1/\sqrt{X\log X}).
\]

This is the required quadratic-form replacement. \(\square\)

\subsection{Theorem 8.7 --- Explicit fixed-mode prime-star
correction}\label{theorem-8.7-explicit-fixed-mode-prime-star-correction}

For every fixed finite deletion set \(S\) and fixed index \(j\),

\[
\boxed{
\lambda_j(A_{S,X})^2-\pi_S(X/a_j)
=4\sum_{\substack{q\le\sqrt X\\q\notin S}}
\frac{r_{q,X}}{1-r_{q,X}}
+\sum_{\substack{q\mid a_j\\q\text{ prime}}}\frac{5-s_{q,X}}{1-s_{q,X}}
+O_{S,j}(1/\log X).
}
\]

\subsubsection{Proof}\label{proof-14}

Insert Lemma 8.6 into Lemma 8.4 and evaluate the direct sum by Lemma
8.2. The count \(\pi_S(Y)\) cancels. The quadratic-form error,
multiplied by \(2\mu=O_{S,j}(\sqrt{X/\log X})\), is
\(O_{S,j}(1/\log X)\). \(\square\)

\subsection{Corollary 8.8 --- Arithmetic control of the oscillation
phase}\label{corollary-8.8-arithmetic-control-of-the-oscillation-phase}

For all sufficiently large \(X\), let

\[
F_{S,j}(X)
=\pi_S(X/a_j)
+4\sum_{\substack{q\le\sqrt X\\q\notin S}}
\frac{r_{q,X}}{1-r_{q,X}}
+\sum_{\substack{q\mid a_j\\q\text{ prime}}}
\frac{5-s_{q,X}}{1-s_{q,X}},
\qquad
\widehat\lambda_{j,X}=\sqrt{F_{S,j}(X)}.
\]

For every fixed finite \(S\) and fixed \(j\), uniformly for real \(t\),

\[
\boxed{
\begin{aligned}
\bigl\|e^{-itA_{S,X}}\delta_{a_j}
&-\cos(\widehat\lambda_{j,X}t)\delta_{a_j}
+i\sin(\widehat\lambda_{j,X}t)\psi_{a_j,X}\bigr\|_2\\
&\ll_{S,j}X^{-1/4}+\frac{|t|}{\sqrt{X\log X}}.
\end{aligned}
}
\]

In particular, the explicit prime-star remainder determines the coherent
centre--shell evolution with \(o(1)\) error throughout every time window
\(|t|=o(\sqrt{X\log X})\).

\subsubsection{Proof}\label{proof-15}

Theorem 8.7 and \(\lambda_j\asymp_{S,j}\sqrt{X/\log X}\) give

\[
|\lambda_j-\widehat\lambda_{j,X}|
=\frac{|\lambda_j^2-F_{S,j}(X)|}
{\lambda_j+\widehat\lambda_{j,X}}
\ll_{S,j}\frac1{\sqrt{X\log X}}.
\]

Combine Corollary 6.2 with the Lipschitz bounds for sine and cosine.
\(\square\)

\subsection{Corollary 8.9 --- Fixed-mode constant
layer}\label{corollary-8.9-fixed-mode-constant-layer}

Let \(B_1\) be the prime Meissel--Mertens constant, defined by
\(\sum_{p\le x}1/p=\log\log x+B_1+o(1)\), and put

\[
\kappa_S
=B_1-\sum_{p\in S}\frac1p+\sum_{p\notin S}\frac1{p(p-1)},
\qquad
c(a)=\sum_{\substack{q\mid a\\q\text{ prime}}}\frac{q-5}{q-1}.
\]

Then, for every fixed finite \(S\) and fixed \(j\),

\[
\boxed{
\lambda_j(A_{S,X})^2
=\pi_S(X/a_j)+4\log\log X+4\kappa_S+c(a_j)+o_{S,j}(1).
}
\]

The case \(j=1\) is \(c(1)=0\). The correction \(c(a)\) is additive over
distinct prime divisors and ignores multiplicity, so for example
\(c(2)=c(4)=-3\), \(c(3)=-1\), \(c(5)=0\), and \(c(6)=-4\).

\subsubsection{Proof}\label{proof-16}

Put \(L=\log X\) and \(\widetilde L=L-\log a\). We use the standard
quantitative consequence of the PNT

\[
\pi_S(t)=\frac{t}{\log t}+O_S\!\left(\frac{t}{\log^2t}\right)
\qquad(t\ge Y/a),
\]

uniformly in this range. When \(q\le Y/a\), it gives \[
r_{q,X}
=\frac{\widetilde L}{q(\widetilde L-\log q)}
+O\!\left(\frac1{qL}+\frac a{\sqrt X}\right)
\] for allowed \(q\). When \(q>Y/a\), the truncated degree \(d_{aq}\)
and therefore \(r_{q,X}\) vanish, while the displayed main term is
\(O(a/Y)\). The errors sum to \(o(1)\). The main term splits as \(1/q\)
plus a logarithmic increment. Mertens' theorem yields
\(\sum_{q\le Y,\,q\notin S}1/q
=\log L-\log 2+B_1-\sum_{p\in S}1/p+o(1)\). Partial summation with
\(\sum_{p\le t}(\log p)/p=\log t+O(1)\) converts the increment into \[
\int_2^Y\frac{d\log t}{\widetilde L-\log t}
=\log\frac{\widetilde L-\log 2}{\widetilde L-L/2}+o(1)
=\log 2+o(1),
\] because \(a\) is fixed. Thus
\(\sum r_{q,X}=\log\log X+B_1-\sum_{p\in S}1/p+o(1)\), exactly as for
\(a=1\). Since \[
\frac{r}{1-r}=r+\frac{r^2}{1-r},
\] extend \(r_{q,X}=0\) for primes \(q>Y\). Chebyshev gives
\(r_{q,X}\ll_S1/q\) and \(\sup_q r_{q,X}\le\rho_S<1\), hence
\(r_{q,X}^2/(1-r_{q,X})\ll_Sq^{-2}\) on a fixed prime index set.
Dominated convergence produces the convergent sum
\(\sum_{q\notin S}1/(q(q-1))\). The up-sum is therefore
\(4\log\log X+4\kappa_S+o(1)\). The finitely many down-star terms tend
to \(c(a)\) by the PNT. Theorem 8.7 completes the proof. \(\square\)

The logarithmic increment is essential here: pointwise convergence
\(r_{q,X}\to1/q\) cannot be inserted directly into the divergent
first-order prime sum. The \(-\log2\) from truncating the
reciprocal-prime sum at \(\sqrt X\) is exactly restored by the increment
integral.

\textbf{Finite-prime interpretation.} The universal correction can
equivalently be written without a separately named constant. Indeed,

\[
\frac1{p-1}=\frac1p+\frac1{p(p-1)},
\]

so, for fixed \(S\),

\[
4\sum_{\substack{p\le X\\p\notin S}}\frac1{p-1}
=4\log\log X+4\kappa_S+o_S(1).
\]

Thus \(\kappa_S\) is the convergent correction that converts the prime
harmonic sum into the truncated \((p-1)^{-1}\)-sum. The truncation at
\(p\le X\) is essential.

\section{9. Uniformity in a logarithmic
window}\label{uniformity-in-a-logarithmic-window}

The fixed-mode proof hides its dependence on the centre inside the
\(O_{S,j}\)-constants. We now track that dependence on the range needed
for the same explicit expansion, including the centre-dependent term
\(c(a)\). Throughout this section \(S\) and \(\varepsilon>0\) are fixed,

\[
a=a(X)\le(\log X)^{1/2-\varepsilon}
\]

is an allowed centre, and \(j(a)\) is the number of allowed positive
integers at most \(a\). Put \(Y=\sqrt X\),

\[
d_c=d_{S,X}(c),
\qquad
\mu=\sqrt{d_a},
\]

and let \(u\) be the positive unit mode of the star at \(a\). Define
\(r_{q,X}=d_{aq}/d_a\), \(s_{q,X}=d_{a/q}/d_a\), and

\[
M_{S,a,X}
=4\sum_{\substack{q\le Y\\q\notin S}}
\frac{r_{q,X}}{1-r_{q,X}}
+\sum_{\substack{q\mid a\\q\text{ prime}}}
\frac{5-s_{q,X}}{1-s_{q,X}}.
\]

All errors below are uniform over this range; no uniformity in \(S\) or
\(\varepsilon\) is claimed.

\subsection{Lemma 9.1 --- Uniform degrees, residuals, and
matching}\label{lemma-9.1-uniform-degrees-residuals-and-matching}

Uniformly on the stated range,

\[
d_a
=\frac{X}{a\log(X/a)}
+O_S\!\left(\frac{X}{a(\log X)^2}\right),
\qquad
\mu\asymp_S\sqrt{\frac{X}{a\log X}},
\]

\[
\langle u,H_{S,X}u\rangle=0,
\qquad
\|H_{S,X}u\|_2^2
=\frac12\pi_S(Y)
+\frac12\sum_{\substack{q\le Y\\q\notin S}}r_{q,X}
+\omega(a)
\asymp_S\frac{\sqrt X}{\log X}.
\]

The degrees \(d_c\) are strictly decreasing near \(a\), consecutive
allowed centres \(a_\pm\) satisfy

\[
\left|\mu-\sqrt{d_{a_\pm}}\right|
\ge\frac{\mu}{4a},
\]

and

\[
\left|\lambda_{j(a)}(A_{S,X})-\mu\right|
\le\|H_{S,X}\|
\le\frac{\mu}{40a}
\]

for all sufficiently large \(X\). Hence \(\lambda_{j(a)}\) is the unique
eigenvalue matched to the star at \(a\).

\subsubsection{Proof}\label{proof-17}

The PNT is uniform on \([Y/a,X/a]\), whose lower endpoint is
\(\sqrt X/(\log X)^{O(1)}\), and gives the degree formula. The exact
first-exit decomposition of Proposition 8.1 gives the residual identity;
its first-order term vanishes by the same unique-factorization argument
as Lemma 7.1. The up-sum is \(O_S(\log\log X)\), while
\(\omega(a)=O(\log a/\log\log a)\), so both are absorbed by
\(\pi_S(Y)\).

The allowed integers are periodic modulo \(P_S\), so consecutive allowed
integers differ by at most \(P_S\). If \(a_+\) is the next allowed
integer, subtracting the two uniform degree estimates gives

\[
d_a-d_{a_+}
=\frac{X(a_+-a)}{aa_+\log X}
\left(1+O_S\!\left(\frac{a}{\log X}\right)\right).
\]

The analogous formula holds for \(d_{a_-}-d_a\). For the closest
possible successor, the limiting coefficient after division by the two
square roots satisfies

\[
a\left(1-\sqrt{\frac{a}{a+1}}\right)
=\frac1{1+1/a+\sqrt{1+1/a}}
\ge1-\frac1{\sqrt2}>\frac14.
\]

A more distant retained successor only increases the separation, the
predecessor separation is larger, and the uniform PNT error is \(o(1)\)
on the logarithmic window. Hence

\[
\left|\mu-\sqrt{d_{a_\pm}}\right|
\ge\frac{\mu}{4a}
\]

for all sufficiently large \(X\), uniformly in the stated window. Since
the degrees are nonincreasing, every earlier star lies above this gap
and every later star below it. Finally Theorem 5.1 and
\(a\le(\log X)^{1/2-\varepsilon}\) imply \(\|H_{S,X}\|=o(\mu/a)\).
Weyl's inequality completes the matching. \(\square\)

\subsection{Lemma 9.2 --- Uniform three-block
reduction}\label{lemma-9.2-uniform-three-block-reduction}

Let \(\mathcal B\) be the support of the star at \(a\). Let \(U\) be the
span of the full large-prime stars centred at

\[
\{aq:q\le Y,\ q\notin S\}
\cup
\{a/q:q\mid a,\ q\text{ prime}\},
\]

isolated centres included, and let
\(W=(\mathcal B\cup\operatorname{supp}U)^\perp\). Relative to
\(\mathcal B\oplus U\oplus W\),

\[
A_{S,X}
=
\begin{pmatrix}
L_{\mathcal B}&K^*&0\\
K&L_U&J^*\\
0&J&C_W
\end{pmatrix},
\qquad
L_U=\bigoplus_c L_c,
\qquad
b=Ku\in U.
\]

The compression to \(U\) is exactly the displayed star direct sum, and
\(J\) is a subblock of \(H_{S,X}\).

\subsubsection{Proof}\label{proof-18}

Every small-prime neighbour of \(a\) is an \(aq\) or \(a/q\). Every
small-prime neighbour of a leaf \(ap\) is an \(apq\) or \((a/q)p\); the
cutoff \(apq\le X\) puts the first vertex in the star at \(aq\), and the
second lies in the star at \(a/q\). Thus there is no
\(\mathcal B\)--\(W\) edge. Unique factorization gives the remaining
claims exactly as in Proposition 8.1 and Lemma 8.5. \(\square\)

\subsection{Lemma 9.3 --- Uniform gaps and complement
self-energy}\label{lemma-9.3-uniform-gaps-and-complement-self-energy}

There are constants \(\rho_S<1\) and \(\delta_S>0\) such that

\[
\sup_q r_{q,X}\le\rho_S,
\qquad
\operatorname{dist}\bigl(\mu,\sigma(L_U)\bigr)\ge\delta_S\mu
\]

uniformly on the stated range. If \(|z-\mu|\le\|H_{S,X}\|\), then

\[
\operatorname{dist}\bigl(z,\sigma(C_W)\bigr)\ge\frac{\mu}{5a},
\]

and, for

\[
T(z)=J^*(z-C_W)^{-1}J,
\]

\[
\|T(z)\|
\ll_S\frac{a^{3/2}}{\sqrt{\log X}},
\qquad
\frac{\|T(z)\|}{\mu}\ll_S\frac{a^2}{\sqrt X}=o(1).
\]

\subsubsection{Proof}\label{proof-19}

For \(q\le Y/a\), the uniform degree estimate gives

\[
r_{q,X}
=\frac{\log(X/a)}
{q(\log(X/a)-\log q)}+o_S(1);
\]

for larger \(q\), \(r_{q,X}=0\). The least allowed prime is therefore
the only possible extremizer, and one may take, for example,
\(\rho_S=3/4\) for large \(X\). Down-stars have
\(s_{q,X}=q+o(1)\ge2+o(1)\), while the kernel and negative branches are
at distance at least \(\mu\). This proves the star-union gap.

Let \(L_W\) be the compression of the large-prime star forest to \(W\).
The centres left in \(W\) are at least one allowed step from \(a\), so
monotonicity of the star degrees and Lemma 9.1 give \[
\operatorname{dist}\bigl(\mu,\sigma(L_W)\bigr)\ge\frac{\mu}{4a}.
\] Weyl's inequality gives
\(\operatorname{dist}(\sigma(C_W),\sigma(L_W))\le\|H_{S,X}\|\). Since
also \(|z-\mu|\le\|H_{S,X}\|\) and \(\|H_{S,X}\|=o(\mu/a)\), for
sufficiently large \(X\) we may take \(2\|H_{S,X}\|\le\mu/(20a)\). Hence
\[
\operatorname{dist}\bigl(z,\sigma(C_W)\bigr)
\ge\frac{\mu}{4a}-2\|H_{S,X}\|
\ge\frac{\mu}{5a}.
\] Therefore

\[
\|T(z)\|
\le\frac{5a\|H_{S,X}\|^2}{\mu},
\]

and Theorem 5.1 gives the two displayed estimates. \(\square\)

\subsection{Lemma 9.4 --- Uniform quadratic-form
comparison}\label{lemma-9.4-uniform-quadratic-form-comparison}

With \(R_U=(\mu-L_U)^{-1}\),

\[
\lambda_{j(a)}-\mu
=\langle b,R_Ub\rangle
+O_S\!\left(
\frac{a^{5/2}}{\sqrt X\,\sqrt{\log X}}
\right),
\]

and

\[
\bigl|\lambda_{j(a)}-\mu\bigr|
\ll_S\sqrt{\frac{a}{\log X}}.
\]

\subsubsection{Proof}\label{proof-20}

First reduce the \(W\)-block at energy \(\lambda_{j(a)}\). Lemma 9.3
keeps the reduced lower block \(L_U+T(\lambda_{j(a)})\) a fixed multiple
of \(\mu\) away from the target. A second Schur reduction on
\(\mathcal B\) is therefore exact. Since the star spectrum is
\(\{\mu,0,-\mu\}\), ordinary isolated-eigenvalue expansion about the
one-dimensional \(\mu\)-eigenspace inside this star block applies.
Indeed, for \(|z-\mu|\le\|H_{S,X}\|\), put

\[
\Sigma_{\mathrm{eff}}(z)
=K^*\bigl(z-L_U-T(z)\bigr)^{-1}K,
\]

then the uniform star-union gap gives, for all sufficiently large \(X\),

\[
\|\Sigma_{\mathrm{eff}}(z)\|
\le \frac{2\|H_{S,X}\|^2}{\delta_S\mu}
\ll_S\sqrt{\frac{a}{\log X}}.
\]

The mixing error is therefore \(O_S(\|\Sigma_{\mathrm{eff}}(z)\|^2/\mu)
=O_S(a^{3/2}/(\sqrt X\sqrt{\log X}))\), and the expansion gives

\[
\lambda_{j(a)}-\mu
=
\left\langle
b,\bigl(\lambda_{j(a)}-L_U-T(\lambda_{j(a)})\bigr)^{-1}b
\right\rangle
+O_S\!\left(
\frac{a^{3/2}}{\sqrt X\,\sqrt{\log X}}
\right).
\]

The star-union gap and Lemma 9.1 make the quadratic form
\(O_S(\sqrt{a/\log X})\).

It remains to replace the reduced resolvent by \(R_U\). Direct inversion
on each up-star and down-star, using Lemma 8.2, gives

\[
\|R_Ub\|_2^2
\ll_S\frac{\pi_S(Y)+\omega(a)}{\mu^2}
\ll_S\frac{a}{\sqrt X}.
\]

Here \(\omega(a)\le\log_2 a=o(\pi_S(Y))\) uniformly in the stated
logarithmic window, so the growing number of down-stars is absorbed by
the up-star contribution.

Put \(D=\mu-\lambda_{j(a)}+T(\lambda_{j(a)})\). Lemma 9.3 and the
preceding bound imply \(\|R_UD\|\ll_Sa^2/\sqrt X=o(1)\), so

\[
(\lambda_{j(a)}-L_U-T)^{-1}
=(I-R_UD)^{-1}R_U.
\]

Estimating the resulting quadratic-form difference by

\[
\|b\|\,\|R_U\|\,\|D\|\,\|R_Ub\|
\]

and using \(\|b\|\ll_SX^{1/4}/\sqrt{\log X}\), \(\|R_U\|\ll_S\mu^{-1}\),
and \(\|D\|\ll_Sa^{3/2}/\sqrt{\log X}\) gives the stated error.
\(\square\)

\subsection{Theorem 9.5 --- Uniform prime-star
remainder}\label{theorem-9.5-uniform-prime-star-remainder}

For fixed \(S\) and \(\varepsilon>0\), uniformly over allowed
\(a\le(\log X)^{1/2-\varepsilon}\),

\[
\boxed{
\lambda_{j(a)}(A_{S,X})^2-\pi_S(X/a)
=M_{S,a,X}
+O_{S,\varepsilon}\!\left(\frac{a^2}{\log X}\right).
}
\]

\subsubsection{Proof}\label{proof-21}

The direct-sum identities of Lemma 8.2 give

\[
2\mu\langle b,R_Ub\rangle-\pi_S(Y)=M_{S,a,X}.
\]

Insert Lemma 9.4 into \[
\lambda_{j(a)}^2-\mu^2
=2\mu(\lambda_{j(a)}-\mu)
+(\lambda_{j(a)}-\mu)^2.
\]

The quadratic-form error contributes \(O_S(a^2/\log X)\); the star-block
mixing and the square contribute \(O_S(a/\log X)\), which is absorbed by
the former because \(a\ge1\). The implied constant is independent of the
moving centre. Since \(a^2/\log X\le(\log X)^{-2\varepsilon}\), this
error is also \(o_{S,\varepsilon}(1)\). Finally
\(\mu^2=\pi_S(X/a)-\pi_S(Y)\). \(\square\)

\subsection{Theorem 9.6 --- Uniform constant
layer}\label{theorem-9.6-uniform-constant-layer}

Under the same hypotheses,

\[
\boxed{
\lambda_{j(a)}(A_{S,X})^2
=\pi_S(X/a)+4\log\log X+4\kappa_S+c(a)
+o_{S,\varepsilon}(1).
}
\]

\subsubsection{Proof}\label{proof-22}

Put \(L=\log X\) and \(\widetilde L=\log(X/a)\). Uniform PNT estimates
give, for \(q\le Y/a\),

\[
r_{q,X}
=\frac{\widetilde L}
{q(\widetilde L-\log q)}
+O_S\!\left(\frac1{qL}+\frac a{\sqrt X}\right),
\]

and \(r_{q,X}=0\) for \(q>Y/a\). The errors sum to \(o(1)\) uniformly.
Moreover,

\[
\frac{\widetilde L-\log 2}{\widetilde L-L/2}
=2\,\frac{1-(\log a+\log 2)/L}{1-2\log a/L}
=2+O\!\left(\frac{1+\log a}{L}\right)
=2+o_{\varepsilon}(1),
\]

uniformly on \(a\le(\log X)^{1/2-\varepsilon}\). Thus the logarithmic
increment in the partial-summation calculation of Corollary 8.9 remains
\(\log 2+o_{\varepsilon}(1)\), and Mertens' theorem gives

\[
\sum_{\substack{q\le Y\\q\notin S}}r_{q,X}
=\log\log X+B_1-\sum_{p\in S}\frac1p+o(1).
\]

The displayed estimate also gives \(r_{q,X}\ll_S1/q\) uniformly. Writing
\(r/(1-r)=r+r^2/(1-r)\), Lemma 9.3 therefore permits dominated
convergence in the quadratic tail and produces

\[
\sum_{q\notin S}\frac1{q(q-1)}.
\]

Thus the up-star contribution is \(4\log\log X+4\kappa_S+o(1)\).

For a prime \(q\mid a\), the same uniform PNT estimate gives

\[
s_{q,X}
=q+O_S\!\left(\frac{q(1+\log q)}{\log X}\right).
\]

For \(f(s)=(5-s)/(1-s)\), one has \(f'(s)=4/(1-s)^2\). Since
\(s_{q,X}\ge(q+1)/2\) uniformly for all large \(X\),

\[
f(s_{q,X})-f(q)
\ll_S\frac{1+\log q}{q\log X}.
\]

Summing over the distinct prime divisors of \(a\), and using
\(\sum_{q\mid a}\log q\le\log a\), shows that the total down-star error
is \(O_S(\log a/\log X)=o(1)\) uniformly on the stated range. Theorem
9.5 completes the proof. \(\square\)

\subsection{Corollary 9.7 --- Uniform ordering and
simplicity}\label{corollary-9.7-uniform-ordering-and-simplicity}

Fix \(S\) and \(\varepsilon>0\), and put

\[
J_X(\varepsilon)
=\#\bigl\{a:\ a\text{ is retained and }
a\le(\log X)^{1/2-\varepsilon}\bigr\}.
\]

For all sufficiently large \(X\), the top \(J_X(\varepsilon)\) positive
eigenvalues are simple and are indexed in decreasing order by the
retained centres in this window. Uniformly for retained \(a<b\) in the
window,

\[
\lambda_{j(a)}(A_{S,X})^2-\lambda_{j(b)}(A_{S,X})^2
=\pi_S(X/a)-\pi_S(X/b)+c(a)-c(b)+o_{S,\varepsilon}(1).
\]

If \(a<b\) are consecutive retained centres, then

\[
\lambda_{j(a)}(A_{S,X})^2-\lambda_{j(b)}(A_{S,X})^2
\sim \frac{X(b-a)}{ab\log X}.
\]

\subsubsection{Proof}\label{proof-23}

Subtract Theorem 9.6 for the two centres. The universal
\(4\log\log X+4\kappa_S\) layer cancels uniformly. For consecutive
retained centres, the uniform degree calculation in Lemma 9.1 gives

\[
\pi_S(X/a)-\pi_S(X/b)
\sim \frac{X(b-a)}{ab\log X}.
\]

Moreover \(|c(n)|\le4+\omega(n)\le4+\log_2n\), so the centre correction
and the uniform \(o(1)\) term are negligible compared with this gap
throughout the logarithmic window. Lemma 9.1 identifies each resulting
simple eigenvalue with the rank \(j(a)\), and these ranks fill
\(1,\ldots,J_X(\varepsilon)\). \(\square\)

\subsection{Corollary 9.8 --- Uniform hub--shell
localization}\label{corollary-9.8-uniform-hubshell-localization}

For each retained centre in the logarithmic window, orient the positive
unit eigenvector \(v_{a,X}^{+}\) of \(\lambda_{j(a)}(A_{S,X})\) toward
the positive unit star mode \(u_{a,X}^{+}\), and put

\[
v_{a,X}^{-}=(-1)^{\Omega(a)}Jv_{a,X}^{+},
\qquad
J\delta_n=(-1)^{\Omega(n)}\delta_n.
\]

Then, uniformly for retained \(a\le(\log X)^{1/2-\varepsilon}\),

\[
\boxed{
\|v_{a,X}^{\pm}-u_{a,X}^{\pm}\|_2
\ll_{S,\varepsilon}a^{3/2}X^{-1/4}.
}
\]

Consequently,

\[
\|v_{a,X}^{\pm}\|_\infty
=\frac1{\sqrt2}
+O_{S,\varepsilon}(a^{3/2}X^{-1/4}),
\]

\[
\operatorname{IPR}(v_{a,X}^{\pm})
=\frac14
+O_{S,\varepsilon}(a^{3/2}X^{-1/4}),
\]

and, for the coordinate projection \(P_{a,X}\) onto the closed star at
\(a\),

\[
\|(I-P_{a,X})v_{a,X}^{\pm}\|_2^2
\ll_{S,\varepsilon}a^3X^{-1/2}.
\]

\subsubsection{Proof}\label{proof-24}

Let \(\eta_X\) be the residual majorant from Theorem 5.1. Lemma 9.1
gives an ordered reference-star gap

\[
\gamma_{a,X}
\gg_S \frac1a\sqrt{\frac{X}{a\log X}},
\]

uniformly on the logarithmic window, while
\(\eta_X\ll X^{1/4}/\sqrt{\log X}\) and \(16\eta_X\le\gamma_{a,X}\) for
all sufficiently large \(X\). The isolated-mode comparison of
Proposition 2.1, applied at the ordered mode from Corollary 9.7 and with
the sign chosen so that \(\langle v_{a,X}^{+},u_{a,X}^{+}\rangle\ge0\),
gives the finite estimate

\[
\|v_{a,X}^{+}-u_{a,X}^{+}\|_2
\le \frac{4\eta_X}{\gamma_{a,X}-2\eta_X}
\ll_{S,\varepsilon}a^{3/2}X^{-1/4}.
\]

Every prime-cover edge changes \(\Omega(n)\) by one, so
\(JA_{S,X}J=-A_{S,X}\) and the same bound holds for the negative
partner. The coordinate and IPR estimates now follow exactly as in
Corollary 6.1. The exact star IPR is \(1/4+1/(4d_{S,X}(a))\), and the
additional term is negligible uniformly on the stated window. Squaring
the off-star norm gives the final estimate. \(\square\)

\subsection{Corollary 9.9 --- Uniform centre--shell
evolution}\label{corollary-9.9-uniform-centreshell-evolution}

Let

\[
\psi_{a,X}
=\frac1{\sqrt{d_{S,X}(a)}}
\sum_{m\in\mathcal L_{a,X}}\delta_m.
\]

Uniformly for retained \(a\le(\log X)^{1/2-\varepsilon}\),

\[
\boxed{
\sup_{t\in\mathbb R}
\left\|
e^{-itA_{S,X}}\delta_a
-\cos(\lambda_{j(a)}t)\delta_a
+i\sin(\lambda_{j(a)}t)\psi_{a,X}
\right\|_2
\ll_{S,\varepsilon}a^{3/2}X^{-1/4}.
}
\]

For all sufficiently large \(X\), the following radicand is positive.
Put

\[
\widehat\lambda_{a,X}
=\sqrt{\pi_S(X/a)+M_{S,a,X}},
\]

Then the explicit first-exit correction also gives

\[
\begin{aligned}
\bigl\|e^{-itA_{S,X}}\delta_a
&-\cos(\widehat\lambda_{a,X}t)\delta_a
+i\sin(\widehat\lambda_{a,X}t)\psi_{a,X}\bigr\|_2\\
&\ll_{S,\varepsilon}
a^{3/2}X^{-1/4}
+\frac{|t|a^{5/2}}{\sqrt{X\log X}}.
\end{aligned}
\]

Thus the explicit finite correction determines the centre--shell phase
with uniform \(o(1)\) error whenever \(|t|=o(\sqrt{X\log X}/a^{5/2})\).

\subsubsection{Proof}\label{proof-25}

Use the positive and negative eigenvectors from Corollary 9.8. Their
symmetric and antisymmetric combinations differ from \(\delta_a\) and
\(\psi_{a,X}\), respectively, by \(O_{S,\varepsilon}(a^{3/2}X^{-1/4})\).
The two eigenvectors acquire the opposite phases
\(e^{\mp it\lambda_{j(a)}}\). Unitarity then gives the same error
uniformly for every real \(t\), exactly as in Corollary 6.2. For the
second estimate, Theorem 9.5 and
\(\lambda_{j(a)}\asymp_{S,\varepsilon}\sqrt{X/(a\log X)}\) show first
that the radicand defining \(\widehat\lambda_{a,X}\) is positive and
then imply

\[
|\lambda_{j(a)}-\widehat\lambda_{a,X}|
\ll_{S,\varepsilon}
\frac{a^2/\log X}{\sqrt{X/(a\log X)}}
=\frac{a^{5/2}}{\sqrt{X\log X}}.
\]

The Lipschitz bounds for sine and cosine cost at most twice this
difference times \(|t|\). \(\square\)

\subsection{Corollary 9.10 --- Collective localization of the
logarithmic
block}\label{corollary-9.10-collective-localization-of-the-logarithmic-block}

Let \(\mathcal U_X\) be the span of the positive star modes
\(u_{a,X}^{+}\), and let \(\mathcal V_X\) be the span of the
corresponding positive adjacency eigenvectors \(v_{a,X}^{+}\), over
retained centres \(a\le(\log X)^{1/2-\varepsilon}\). If
\(P_{\mathcal U_X}\) and \(P_{\mathcal V_X}\) are the orthogonal
projections onto these subspaces, then

\[
\boxed{
\|P_{\mathcal V_X}-P_{\mathcal U_X}\|
\ll_{S,\varepsilon}
X^{-1/4}(\log X)^{1-2\varepsilon}
=o_{S,\varepsilon}(1).
}
\]

\subsubsection{Proof}\label{proof-26}

The star modes are orthonormal because their supports are disjoint, and
the adjacency eigenvectors are orthonormal by Corollary 9.7. Let \(U_X\)
and \(V_X\) be the synthesis isometries carrying the standard basis of
the centre-index space to these two families. Corollary 9.8 gives

\[
\|V_X-U_X\|_{\mathrm{HS}}^2
\ll_{S,\varepsilon}X^{-1/2}
\sum_{a\le(\log X)^{1/2-\varepsilon}}a^3
\ll_{S,\varepsilon}X^{-1/2}(\log X)^{2-4\varepsilon}.
\]

Since \(P_{\mathcal V_X}=V_XV_X^*\) and \(P_{\mathcal U_X}=U_XU_X^*\),

\[
\|P_{\mathcal V_X}-P_{\mathcal U_X}\|
\le2\|V_X-U_X\|
\le2\|V_X-U_X\|_{\mathrm{HS}}.
\]

Taking square roots proves the claim. \(\square\)

The mode term depends only on the distinct prime divisors:

\[
c(2)=c(4)=-3,\qquad
c(3)=-1,\qquad
c(5)=0,\qquad
c(6)=-4.
\]

For two common deletion sets,

\[
\kappa_\varnothing
=B_1+\sum_p\frac1{p(p-1)},
\qquad
\kappa_{\{2\}}
=B_1-\frac12+\sum_{p>2}\frac1{p(p-1)}.
\]

The graph is bipartite under \((-1)^{\Omega(n)}\), so every negative
extreme eigenvalue is the negative of its positive partner and satisfies
the same squared law.

The error in Theorem 9.5 also records the present method boundary. The
single-centre first-exit reduction gives constant-order spectral
precision when \(a^2/\log X=o(1)\), hence throughout
\(a=o(\sqrt{\log X})\). Extending the constant-layer expansion farther
would require a smaller complement-replacement error or a larger
retained block; no obstruction beyond this reduction is asserted here.

\subsection{9.1 Comparison with classical spectral-radius
bounds}\label{comparison-with-classical-spectral-radius-bounds}

For \(n\ge2\),

\[
\deg_{G_{S,X}}(n)
\le\pi_S(X/2)+\omega(n)
\le\pi_S(X/2)+\log_2X.
\]

Since \(\pi_S(X)-\pi_S(X/2)\asymp X/\log X\), the root is the unique
maximum-degree vertex for all sufficiently large \(X\), with

\[
\Delta(G_{S,X})=\deg(1)=\pi_S(X).
\]

The induced root star gives the classical lower bound
\(\lambda_1\ge\sqrt\Delta\). Corollary 8.9 determines its exact
second-order excess:

\[
\boxed{
\lambda_1-\sqrt\Delta
=
\frac{4\log\log X+4\kappa_S+o_S(1)}
{\lambda_1+\sqrt{\pi_S(X)}}
=
\frac{4\log\log X+4\kappa_S+o_S(1)}
{2\sqrt{\pi_S(X)}}.
}
\]

At the other extreme, let \(N_S(X)=|V_S(X)|\) and \(m_{S,X}\) be the
number of edges. Elementary summation gives

\[
N_S(X)\sim\delta_SX,
\qquad
m_{S,X}
=\sum_{\substack{p\le X\\p\notin S}}N_S(X/p)
\sim\delta_SX\log\log X,
\]

where \(\delta_S=\prod_{p\in S}(1-1/p)\). Hong's general bound

\[
\lambda_1\le\sqrt{2m_{S,X}-N_S(X)+1}
\]

is therefore of order \(\sqrt{X\log\log X}\), whereas the true scale is
\(\lambda_1\asymp\sqrt{X/\log X}\). The generic upper bound is larger by
order \(\sqrt{\log X\log\log X}\); it does not see the prime-star
cancellation.

\subsection{9.2 Finite illustration}\label{finite-illustration}

For \(S=\varnothing\), put

\[
D_{a,X}
=\lambda_{j(a)}(A_X)^2-\pi(X/a)-4\log\log X-4\kappa.
\]

Corollary 8.9 predicts \(D_{a,X}\to c(a)\). The following contrasts test
three features of the centre correction while cancelling the common
constant layer:

\[
D_{4,X}-D_{2,X}\longrightarrow0,
\qquad
D_{5,X}-D_{1,X}\longrightarrow0,
\]

\[
D_{6,X}-D_{2,X}-D_{3,X}+D_{1,X}\longrightarrow0.
\]

They respectively test insensitivity to prime-power multiplicity, the
zero contribution of the prime \(5\), and additivity over distinct prime
divisors. The full adjacency matrix was assembled in compressed sparse
row format, and its largest eigenvalues were computed by the symmetric
Lanczos method through ARPACK with tolerance \(10^{-10}\); no
star-compressed eigenproblem was used. The value of \(\kappa\) cancels
identically from each contrast.

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
\(X\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(D_{4,X}-D_{2,X}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(D_{5,X}-D_{1,X}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(D_{6,X}-D_{2,X}-D_{3,X}+D_{1,X}\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(10^5\) & \(-0.347015\) & \(-0.758249\) & \(-0.218576\) \\
\(10^6\) & \(-0.257172\) & \(-0.706250\) & \(-0.012184\) \\
\(10^7\) & \(-0.188205\) & \(-0.596186\) & \(-0.025043\) \\
\end{longtable}
}

All three contrasts are closer to the predicted value zero at \(X=10^7\)
than at \(X=10^5\); the additive contrast has magnitude below \(0.03\)
at both \(10^6\) and \(10^7\). The individual \(D_{a,X}\) retain a
visibly centre-dependent \(1/\log X\) drift. For the displayed
nontrivial centres, the coefficient \((\log X)(D_{a,X}-c(a))\) is
empirically approximately proportional to \(\omega(a)\). The contrasts
cancel much of that drift. This is a finite-size observation, not an
additional asymptotic assertion.

For a direct test of the finite remainder, let \(M_{a,X}\) denote the
explicit up-star plus down-star sum on the right-hand side of Theorem
8.7, and put

\[
E_{a,X}
=\lambda_{j(a)}(A_X)^2-\pi(X/a)-M_{a,X}.
\]

Theorem 8.7 gives \(E_{a,X}=O_a(1/\log X)\). The following direct
numerical values test this finite-sum statement for the first two
centres. The case \(a=2\) includes the nonzero down-star contribution.

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
\(X\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(E_{1,X}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\((\log X)E_{1,X}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(E_{2,X}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\((\log X)E_{2,X}\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(10^4\) & \(1.345224\) & \(12.389966\) & \(2.103328\) &
\(19.372365\) \\
\(10^5\) & \(0.990617\) & \(11.404905\) & \(1.599306\) &
\(18.412693\) \\
\(10^6\) & \(0.753793\) & \(10.414028\) & \(1.248529\) &
\(17.249064\) \\
\(10^7\) & \(0.609552\) & \(9.824822\) & \(1.025544\) & \(16.529817\) \\
\(10^8\) & \(0.527548\) & \(9.717795\) & \(0.884951\) & \(16.301398\) \\
\end{longtable}
}

These finite values illustrate the theorem's normalization; they are not
used in its proof.

\section{10. Conclusion}\label{conclusion}

Theorem 8.7 identifies the correction to every fixed squared extreme
eigenvalue as an explicit sum over up-stars and down-stars. Corollary
8.8 shows that this finite remainder controls the coherent centre--shell
phase on time windows \(o(\sqrt{X\log X})\), and Corollary 8.9 evaluates
it as \(4\log\log X+4\kappa_S+c(a_j)+o_{S,j}(1)\). Theorems 9.5--9.6
give the quantitative finite-sum error \(O_{S,\varepsilon}(a^2/\log X)\)
and keep the evaluated constant layer uniformly through the logarithmic
window \(a\le(\log X)^{1/2-\varepsilon}\). Corollary 9.7 identifies the
resulting growing block as simple and ordered by its arithmetic centres.
Corollaries 9.8--9.9 show that the same block is uniformly localized on
its prime stars and supports exact-frequency centre--shell evolution,
uniformly for all real times; on the stated growing time window, its
frequency may be replaced by the explicit first-exit expression
\(\sqrt{\pi_S(X/a)+M_{S,a,X}}\). Corollary 9.10 packages these
individual estimates as operator-norm convergence of the whole
logarithmic-window spectral projection to the corresponding prime-star
projection. Thus the arithmetic cutoff produces an exact prime-star
boundary, first-order coupling vanishes, and the surviving self-energy
is evaluated through constant order. The extreme spectrum is therefore
determined by the star degrees, the universal up-star term, and the
divisor correction \(c(a_j)\). The proved uniform range is the family of
fixed-power windows \(a\le(\log X)^{1/2-\varepsilon}\) with fixed
\(\varepsilon>0\). The larger condition \(a=o(\sqrt{\log X})\) is
suggested by the scalar remainder but is not asserted here; neither
range is claimed as a barrier for other spectral methods.

\section*{Declarations and code
availability}\label{declarations-and-code-availability}
\addcontentsline{toc}{section}{Declarations and code availability}

\subsection*{Formalization and software
availability}\label{formalization-and-software-availability}
\addcontentsline{toc}{subsection}{Formalization and software
availability}

The accompanying Lean 4 development formalizes three selected results
from the manuscript. Their registered declarations are

\[
\begin{aligned}
&\texttt{PrimeStar.palomar\_uniform\_finite\_prime\_sum},\\
&\texttt{PrimeStar.palomar\_top\_finite\_prime\_sum},\\
&\texttt{PrimeStar.palomar\_uniform\_explicit\_frequency\_dynamics}.
\end{aligned}
\]

The first is the uniform finite-prime-sum form of Theorem 9.6 on
\(a\le(\log X)^{1/2-\varepsilon}\); the second is its \(S=\varnothing\),
\(a=1\) largest-eigenvalue specialization displayed in the abstract; and
the third is the finite localization-plus-phase estimate at frequency
\(\sqrt{\pi_S(X/a)+M_{S,a,X}}\) underlying Corollary 9.9. The
development also contains supporting results for the star decomposition,
spectral matching, first-exit identities, eigenvector localization,
bipartite pairing, and exact-frequency adjacency evolution. Corollary
9.10's collective projection statement is proved in the manuscript but
is not one of the three declarations selected by the Palomar record.

The formalization is registered as
\href{https://palomar-registry.org/entry?id=PALOMAR-2026-08-29-000017\&version=2}{PALOMAR-2026-08-29-000017, version 2}
{[}22{]}. The registered source is the public repository
\url{https://github.com/shaikidris/prime-star-spectra-formalization} at
immutable commit \path{fe3fe9fa41f5c69d9e1e16abc6da144511f778b0};
Palomar also preserves that source and its pinned dependencies. The
project uses Lean 4.32.0, Mathlib commit
\path{3dffaf2f18b47d11948f6390838ea6f2ae662aaf}, and
\path{PrimeNumberTheoremAnd} commit
\path{7715064f690d0689f30889846f4e2c5e7ec0c47e}. A local reproduction is

\begin{Shaded}
\begin{Highlighting}[]
\NormalTok{lake exe cache get}
\NormalTok{lake build}
\NormalTok{lake build PrimeCoverChallenge PrimeCoverSolution}
\NormalTok{lake build PrimeStar.Main PrimeStar.Audit}
\end{Highlighting}
\end{Shaded}

Palomar's registered mechanical verification reports only
\path{propext}, \path{Classical.choice}, and \path{Quot.sound} for the
selected roots. The Lean source is licensed under Apache-2.0; the paper
is licensed separately under CC BY 4.0.

\subsection*{Declaration of competing
interest}\label{declaration-of-competing-interest}
\addcontentsline{toc}{subsection}{Declaration of competing interest}

The author declares no known competing financial interests or personal
relationships that could have appeared to influence the work reported in
this paper.

\subsection*{Funding}\label{funding}
\addcontentsline{toc}{subsection}{Funding}

This research received no external funding.

\subsection*{Data availability}\label{data-availability}
\addcontentsline{toc}{subsection}{Data availability}

No external datasets were used. The finite numerical outputs in Section
9 are reproducible from the scripts in the source repository and are not
used as premises of any theorem.

\subsection*{Declaration of generative AI and AI-assisted technologies
in the manuscript preparation
process}\label{declaration-of-generative-ai-and-ai-assisted-technologies-in-the-manuscript-preparation-process}
\addcontentsline{toc}{subsection}{Declaration of generative AI and
AI-assisted technologies in the manuscript preparation process}

During preparation, the author used ChatGPT and OpenAI Codex for proof
exploration, manuscript editing, diagnostic code, and Lean 4
formalization. The author reviewed and edited all outputs and takes
responsibility for the content of the manuscript.

\section*{References}\label{references}
\addcontentsline{toc}{section}{References}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  F. Benaych-Georges, C. Bordenave, and A. Knowles, ``Largest
  eigenvalues of sparse inhomogeneous Erdős--Rényi graphs,''
  \emph{Annals of Probability} 47 (2019), 1653--1676.
  \url{https://arxiv.org/abs/1704.02953}
\item
  M. Krivelevich and B. Sudakov, ``The largest eigenvalue of sparse
  random graphs,'' \emph{Combinatorics, Probability and Computing} 12
  (2003), 61--72. \url{https://arxiv.org/abs/math/0106066}
\item
  A. Frieze and C. E. Tsourakakis, ``High Degree Vertices, Eigenvalues
  and Diameter of Random Apollonian Networks,''
  \url{https://arxiv.org/abs/1104.5259}.
\item
  R. Abiya and G. Ambika, ``Patterns of primes and composites on
  divisibility graph,'' \url{https://arxiv.org/abs/2010.12153}.
\item
  J. L. Merzel, J. Mináč, T. T. Nguyen, and N. D. Tân, ``On divisibility
  relation graphs,'' \url{https://arxiv.org/abs/2507.06873}.
\item
  M. Anđelić and C. M. da Fonseca, ``Cover matrices of posets and their
  spectra,'' \emph{Czechoslovak Mathematical Journal} 59 (2009),
  1077--1085. \url{https://doi.org/10.1007/s10587-009-0075-6}
\item
  P. Rowlinson, ``More on graph perturbations,'' \emph{Bulletin of the
  London Mathematical Society} 22 (1990), 209--216.
  \url{https://doi.org/10.1112/blms/22.3.209}
\item
  C. Dalfó, M. A. Fiol, and E. Garriga, ``A differential approach for
  bounding the index of graphs under perturbations,'' \emph{Electronic
  Journal of Combinatorics} 18 (2011), P172.
  \url{https://doi.org/10.37236/659}
\item
  C. Davis and W. M. Kahan, ``The rotation of eigenvectors by a
  perturbation. III,'' \emph{SIAM Journal on Numerical Analysis} 7
  (1970), 1--46. \url{https://doi.org/10.1137/0707001}
\item
  T. Kato, \emph{Perturbation Theory for Linear Operators}, 2nd ed.,
  Springer,

  \begin{enumerate}
  \def\labelenumii{\arabic{enumii}.}
  \setcounter{enumii}{1994}
  \tightlist
  \item
  \end{enumerate}
\item
  R. A. Horn and C. R. Johnson, \emph{Matrix Analysis}, 2nd ed.,
  Cambridge University Press, 2013.
\item
  G. Dusson, I. M. Sigal, and B. Stamm, ``The Feshbach--Schur map and
  perturbation theory,'' in \emph{Partial Differential Equations,
  Spectral Theory, and Mathematical Physics}, EMS Series of Congress
  Reports (2021), 65--88. \url{https://doi.org/10.4171/ECR/18-1/5}.
\item
  Y. Hong, ``A bound on the spectral radius of graphs,'' \emph{Linear
  Algebra and its Applications} 108 (1988), 135--139.
  \url{https://doi.org/10.1016/0024-3795(88)90183-8}
\item
  H. L. Montgomery and R. C. Vaughan, \emph{Multiplicative Number Theory
  I: Classical Theory}, Cambridge University Press, 2007.
\item
  J. Alt, R. Ducatez, and A. Knowles, ``Poisson statistics and
  localization at the spectral edge of sparse Erdős--Rényi graphs,''
  \url{https://arxiv.org/abs/2106.12519}.
\item
  S. Salimi, ``Continuous-time quantum walks on star graphs,''
  \emph{Annals of Physics} 324 (2009), 1185--1193.
  \url{https://doi.org/10.1016/j.aop.2009.03.002}
\item
  A. Chan, G. Coutinho, C. Tamon, L. Vinet, and H. Zhan, ``Quantum
  fractional revival on graphs,''
  \url{https://arxiv.org/abs/1801.09654}.
\item
  W. W. Barrett, R. W. Forcade, and A. D. Pollington, ``On the spectral
  radius of a (0,1) matrix related to Mertens' function,'' \emph{Linear
  Algebra and its Applications} 107 (1988), 151--159.
  \url{https://doi.org/10.1016/0024-3795(88)90241-8}.
\item
  W. W. Barrett and T. J. Jarvis, ``Spectral properties of a matrix of
  Redheffer,'' \emph{Linear Algebra and its Applications} 162--164
  (1992), 673--683. \url{https://doi.org/10.1016/0024-3795(92)90401-U}.
\item
  J. Kline, ``A sparser matrix representation of the Mertens function,''
  \emph{Linear Algebra and its Applications} 581 (2019), 354--366.
  \url{https://doi.org/10.1016/j.laa.2019.07.021}.
\item
  J. Kline, ``On the eigenstructure of sparse matrices related to the
  prime number theorem,'' \emph{Linear Algebra and its Applications} 584
  (2020), 409--430. \url{https://doi.org/10.1016/j.laa.2019.09.022}.
\item
  I. A. Shaik, ``Prime-star spectra formalization,'' Palomar Registry,
  PALOMAR-2026-08-29-000017, version 2 (2026).
  \url{https://palomar-registry.org/entry?id=PALOMAR-2026-08-29-000017&version=2}.
\end{enumerate}

\end{document}